\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.4in,paperheight=10in,textwidth=5.28in,textheight=7.78in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Prescribing isomorphism fields of curves},pdfauthor={David Ganz}}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\G}{\Gamma}
\newcommand{\D}{\mathcal D}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\barK}{\overline K}
\newcommand{\ka}{K^{\rm sep}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\gs}[1]{\langle #1\rangle}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ind}{ind}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\vspace{-2.5em}\bfseries\Large Prescribing isomorphism fields of curves}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
Fix a finite Galois extension. We characterize the systems of equivalence relations on a finite list of labels that record which twists of a smooth projective curve become isomorphic over each intermediate field. Every system compatible with conjugation, base change and splitting is realized in arbitrarily large genus, with the full geometric automorphism group symmetric, alternating simple, or supersolvable and metabelian. We give an exact Sylow criterion for an abelian geometric automorphism group.

For two curves one can prescribe any finite antichain of finite separable extensions as the minimal isomorphism fields, up to embedding. This answers the nontrivial separable case of Question 1.14 of Goldstein, Guralnick, Howe and Zieve. We also explain the obstruction over imperfect fields.

Over each number field we construct everywhere locally isomorphic curves for which the degrees of isomorphism extensions form any prescribed nonempty finite union of sets of multiples. The Jacobians are isogenous over the ground field. The isogeny degree can avoid any prescribed finite set of primes prime to the gcd of the isomorphism degrees.
\end{abstract}

\tableofcontents

\section{Introduction}\label{intro}
When two curves become isomorphic over a field $L$, they become
isomorphic over every larger field. Few other constraints seem
apparent if the genus and automorphism group are free. Even the
following special case has some subtleties. Suppose two extensions
are given in advance and are linearly disjoint. Can one arrange for
both of them to be minimal among extensions making a pair of curves
isomorphic? This is Question 1.14 of Goldstein, Guralnick, Howe and
Zieve \cite{gghz}.

We consider the fields themselves, and we allow many curves to
become isomorphic in different groupings at different fields. A
classification is possible over a fixed finite Galois extension. Its
proof starts with a distinction between conjugacy on individual
elements and simultaneous conjugacy on a whole subgroup. The first
only tests cyclic subgroups. The second tests the entire subgroup. The distinction will also
explain why the Jacobians in some of our constructions are isogenous.

A curve here is a smooth projective geometrically integral curve.
Isomorphisms are unpointed. A field over $K$ comes with its structure
map from $K$, and all embeddings between such fields respect this map.
We impose no perfection assumption unless stated. We write
$\barK$ and $\ka$ for an algebraic and a separable closure.

\subsection{Fields and equivalence relations}
Let $L/K$ be finite Galois with group $\G$. For an extension $F/K$,
choose a $K$-embedding of $L$ in an algebraic closure of $F$. Put
\begin{equation}\label{image}
 J_F=\operatorname{im}\bigl(\Gal(LF/F)\longrightarrow\G\bigr).
\end{equation}
This subgroup is well defined up to conjugacy. For an intermediate
field $F=L^J$ we can use the given inclusion and get $J_F=J$.

\begin{definition}\label{admissible}
A system of relations for $\G$ on a finite nonempty set $I$ consists
of one equivalence relation $R_J$ on $I$ for every $J\le\G$. Call it
admissible if
\begin{align}
 R_{gJg^{-1}}&=R_J &&(g\in\G),\label{R1}\\
 R_J&\subseteq R_U &&(U\le J),\label{R2}\\
 R_1&=I\times I.\label{R3}
\end{align}
Curves $C_i/K$ realize the system if, for every extension $F/K$,
\begin{equation}\label{goal}
 (C_i)_F\simeq (C_j)_F\quad\Longleftrightarrow\quad i\,R_{J_F}\,j .
\end{equation}
\end{definition}

For curves pairwise isomorphic over $L$, the relations on the
intermediate fields must satisfy \eqref{R1}--\eqref{R3}. Conjugation
carries isomorphisms to isomorphisms, base extension preserves them,
and $L$ splits every pair. The assertion for \emph{all} $F$ in
\eqref{goal} requires additional care. We will have the stronger
property that every geometric isomorphism, including every geometric
automorphism, is defined over $L$.

\begin{theorem}[Simultaneous realization]\label{main}
For every admissible system for $\Gal(L/K)$ and every $g_0\ge2$
there is a realization of common genus $g\ge g_0$. All geometric isomorphisms are defined over $L$. One may
choose the full geometric automorphism group to be
\begin{enumerate}
\item a symmetric group,
\item a nonabelian simple alternating group, or
\item a supersolvable metabelian group.
\end{enumerate}
The degree of the permutation group or the order of the metabelian
group may be bounded independently of $g_0$.
\end{theorem}

Here and below an arbitrary lower bound on the genus does not mean
prescription of the exact genus. Even the automorphism group alone
can impose severe genus constraints.

\begin{theorem}[Abelian criterion]\label{abel}
Under the splitting requirement on all geometric isomorphisms, a
realization as in Theorem~\ref{main} with abelian geometric
automorphism group exists if and only if
\begin{equation}\label{syltest}
 R_J=\bigcap_{p\mid |J|}R_{P_p}
 \qquad(P_p\in\Syl_p(J))
\end{equation}
for every $J\le\G$. The intersection for $J=1$ is universal.
For nilpotent $\G$ the same test characterizes realizability with
nilpotent geometric automorphism group.
\end{theorem}

For abelian realization it suffices to use a product of elementary
abelian groups with suitable Galois actions. Trivial Galois action
would force a different problem. The nilpotent necessity in
Theorem~\ref{abel} is an application of the local conjugacy theorem
of Losey and Stonehewer, or Burkhart's cohomological decomposition
\cite{losey,burkhart}. We give a direct torsor proof and also a
quaternion example illustrating the role of the hypothesis on $\G$.

\subsection{The field question}
An isomorphism field of $C,D$ is an extension over which they
are isomorphic. It is minimal if no proper intermediate field is
an isomorphism field. Let $\mathcal M$ be a finite nonempty list
of finite separable extensions of $K$. The condition
\begin{equation}\label{splittest}
 M\hookrightarrow F\text{ for at least one }M\in\mathcal M
\end{equation}
is an instance of an admissible system for two labels, upon taking
a common Galois closure.

\begin{corollary}\label{fields}
For each such list there are curves $C,D$ of arbitrarily large
common genus for which \eqref{splittest} describes the isomorphism
fields exactly. In particular the minimal members of the list under
embedding are precisely the minimal isomorphism fields up to
$K$-isomorphism.
\end{corollary}

For nontrivial linearly disjoint separable extensions the answer to
\cite[Question 1.14]{gghz} is therefore positive over the given base.
For inseparable extensions the unrestricted assertion is false.
Section~\ref{fieldssec} treats this boundary and explains the convention
about trivial extensions. In genus at least two one can also recover the
finite antichain description in the opposite direction by taking the
closed points of the isomorphism scheme.

\subsection{Arithmetic applications}
Over a finite field there is only one extension of each finite degree
up to isomorphism. Over a number field, by contrast, even if each pair
of curves becomes isomorphic over an extension of degree $d$, there
need not be a common witness of degree $d$. We give a construction
that keeps a common witness for all the pairs prescribed at that
degree.

\begin{theorem}\label{localintro}
Let $K$ be a number field and $\D$ a finite nonempty set of positive
integers. For any finite number of labels there exist curves of
arbitrarily large common genus such that
\begin{enumerate}
\item all are isomorphic over every completion of $K$,
\item for any two different labels the finite degrees of isomorphism
fields are precisely
\[
 \bigcup_{d\in\D}d\Z_{>0},
\]
\item for every finite set of primes avoiding the prime divisors of
$\gcd(\D)$, the Jacobians are pairwise $K$-isogenous by isogenies
of degrees divisible by none of the chosen primes.
\end{enumerate}
The curves can be fixed before choosing the primes.
\end{theorem}

A choice $\D=\{m,m+1\}$ with $m\ge2$ gives a finite \'etale
isomorphism scheme with points everywhere locally, a zero-cycle of
degree one and least closed-point degree $m$. The automorphism group
may be supersolvable and metabelian. This yields a failure of a
rational-point implication for torsors under \emph{disconnected}
groups. The connectedness conditions in questions on zero-cycles
such as those considered by Totaro \cite{totaro} matter here.

The proof gives criteria for the isogenies in terms of the original
relations, valid for arbitrary base fields. In particular we obtain
an exact test for isomorphisms of the associated permutation modules
in each characteristic. This part uses the modular fixed-point
criterion reviewed by Webster \cite[Lemma 2.1]{webster}.

\subsection{Relation to earlier work}
The construction in \cite[Theorem 1.3]{gghz} prescribes two coprime
minimal degrees after allowing a finite extension of a prescribed
prime field as the ground field. That paper also studies small genera,
gives explicit examples, and considers more curves and more degrees
in its final section. Our field prescription instead fixes $K$ and the
extensions and allows the genus to grow. It gives neither small-genus
bounds nor equations of particularly low degree.

We use Bragg's prescription of the full automorphism group scheme
of a curve \cite[Theorems 1.1 and 1.2]{bragg}. The arguments for
handling many fields simultaneously take place before this geometric
input. The symmetric-group proof uses the table of marks, a classical
part of Burnside ring theory \cite{burnside,tomdieck,bouc}. The formula
for the inverse at a single coordinate is the usual idempotent formula
of Gluck and Yoshida \cite{gluck,yoshida}. We use it to bound the size
of the permutation realization and to compute the minimum size in one
extreme case. These questions concern agreement on entire subgroups,
a finer requirement than equality of permutation characters in the
study of Brauer relations \cite{bartel}.

An isomorphism between integral permutation modules can transfer
geometric structures in considerable generality. Prasad
\cite{prasad} constructs examples with isomorphic unpolarized
Jacobians using a result of Scott \cite{scott}. Here a permutation
module for a semidirect product records two different actions at once.
It controls rational and prime-to-specified-primes isogenies between
twists. In the number field case isogeny without degree control also
follows from Faltings' isogeny theorem and Chebotarev density
\cite{faltings,neukirch}.

We recall descent in Section~\ref{descent}. Sections~\ref{marks}
and~\ref{fieldssec} give the first two realizations and the field
consequences. Sections~\ref{sizes}--\ref{example} treat size and
automorphism constraints. Sections~\ref{ff} and~\ref{torsor} handle
finite fields. Sections~\ref{integral}--\ref{arithmetic} connect
cyclic and modular tests to the arithmetic examples.

\section{The descent test}\label{descent}
We fix $L/K$ and $\G$ as above. In this section we work with a
finite group $H$ on which $\G$ acts by automorphisms. Its order
may be divisible by the characteristic of $K$. The associated
group scheme is finite \'etale even in this case. An example is the
constant group scheme with abstract group of order $p$ over a
field of characteristic $p$.

\subsection{Geometric automorphisms}
We recall the inputs at the level of schemes. For an algebraic
closure $\barK$, the group $H$ to be used is
$\Aut(C_{\barK})$, with its descent action. Smooth curves of genus
at least two have a finite \'etale automorphism scheme. Here is one
way to see the features of this assertion needed below.

\begin{lemma}\label{etale}
For smooth projective geometrically integral curves $C,D$ of the same
genus $g\ge2$, the isomorphism scheme $\Isom(C,D)$ is finite \'etale
over the base and commutes with extension of scalars. After extending
between algebraically closed fields there are no new isomorphisms.
\end{lemma}

\begin{proof}
The third power of the canonical bundle is very ample by the degree
criterion for line bundles on curves, since $6g-6\ge2g+1$
\cite[Chapter IV]{hartshorne}. Formation of its space of global
sections commutes with field extension. The two complete embeddings
are functorial under isomorphism. After choosing bases, the projective
linear transformations carrying the first embedded curve to the
second form a closed subscheme of the projective linear group. Indeed
one may require the pullbacks of finitely many homogeneous ideal
generators to vanish on the first curve, with the reverse condition
on the inverse. These conditions are closed in the group and can be
checked on matrices lifting the projective transformations. This
description gives the isomorphism scheme. An isomorphism induces the
unique ambient transformation by the complete linear systems, and
the two constructions are inverse in families. Equivalently one can
use the isomorphism functor of smooth curves in the construction of
their moduli stack \cite{dm}.

Over an algebraic closure a nonempty isomorphism scheme is a translate
of the automorphism scheme. The tangent space at the identity consists
of global vector fields, by interpreting infinitesimal automorphisms
as derivations. The tangent bundle has degree $2-2g<0$, so this space
vanishes. Translation gives zero tangent space at every closed point.
The finite type geometric scheme is therefore zero dimensional and
reduced, hence a finite disjoint union of points. This descends to the
finite \'etale assertion and also proves the last claim.
\end{proof}

The following existence theorem is the geometric realization input.
It is important that it gives the entire automorphism scheme. An
embedding of $H$ into a larger automorphism group would leave
additional potential identifications.

\begin{theorem}[Bragg {\cite[Theorems 1.1 and 1.2]{bragg}}]\label{bragg}
For any field $K$ and finite \'etale group scheme $\mathcal H/K$ there
are smooth proper geometrically integral curves over $K$ of arbitrarily
large genus with automorphism group scheme isomorphic to $\mathcal H$.
For a constant finite group one can in particular arrange that all
geometric automorphisms are rational over $K$.
\end{theorem}

Proper smooth integral curves over a field are projective. In the
range we use, this also follows directly from the tricanonical
embedding. By the equivalence of finite \'etale schemes over $K$
with finite continuous $\Gal(\ka/K)$-sets \cite{sgai,stacks}, the
group with action $H$ gives a group scheme $\mathcal H$ via the
quotient $\Gal(\ka/K)\twoheadrightarrow\G$. More concretely, take
the product of copies of $L$ indexed by $H$ with semilinear action
\[
 (g a)_x=g(a_{g^{-1}(x)}).
\]
Taking invariants gives the required coordinate algebra. The maps
dual to multiplication, identity and inverse descend since the
permutations act by group automorphisms. We can thus arrange
\[
 \Aut(C_{\barK})=\Aut(C_L)=H
\]
under an identification for which the natural action on $\Aut(C_L)$
is the prescribed action.

\subsection{Cocycles and isomorphisms}
Write $g(x)$ for the action on $H$. A cocycle is a function
$z:\G\to H$ with
\begin{equation}\label{coc}
 z(gg')=z(g)g(z(g')) .
\end{equation}
The value at the identity is necessarily $1$. The action of $g$ on
$C_L$ coming from the $K$-structure is denoted by $\sigma_g$,
with the convention $\sigma_g\sigma_{g'}=\sigma_{gg'}$. In
particular
\[
 \sigma_g x\sigma_g^{-1}=g(x).
\]
One may equivalently use conjugation on the defining equations of
morphisms. The semilinear transformations
\[
 z(g)\sigma_g
\]
constitute a descent action by \eqref{coc}. Write $C_z$ for the
descended curve, with its chosen identification over $L$. This
construction is the usual twisting correspondence for nonabelian
cohomology \cite[Chapters I and III]{serre}.

For completeness the descent is effective here without a rational
point on the curve. The tricanonical bundle has a canonical
linearization for the semilinear action, using functoriality of
differentials and inverse pullback on sections. Its space of sections
has a basis of invariant vectors over $L$ by Galois descent for vector
spaces. In these coordinates each graded piece of the homogeneous
ideal is a semilinearly stable subspace and is spanned by its
invariants. The resulting ideal over $K$ cuts out the descent, since
its scalar extension is exactly the original ideal. Smoothness and
geometric integrality follow after base change. A morphism over the
splitting field compatible with the two descent actions descends by
faithfully flat descent for morphisms \cite{stacks}.

\begin{lemma}[Fixed points]\label{fixed}
Given cocycles $z,w$, define an action on the set $H$ by
\begin{equation}\label{star}
 g*t=z(g)g(t)w(g)^{-1}.
\end{equation}
Then the isomorphisms from $(C_w)_F$ to $(C_z)_F$ correspond to
the $J_F$-fixed points of this action. Every geometric isomorphism
between these curves is defined over $L$ before base change to $F$.
\end{lemma}

\begin{proof}
Equation \eqref{coc} for both cocycles shows that \eqref{star} is an
action. Over $L$ the two curves are identified with $C_L$. The
geometric maps between them therefore correspond exactly to the
elements of $H$, and all are defined over $L$. Over $LF$ the list is
unchanged by Lemma~\ref{etale}. A map represented by $t\in H$
descends precisely when it intertwines the two actions of
$\Gal(LF/F)$. For every $g$ in the image this means
\[
 t w(g)=z(g)g(t),
\]
which is the fixed-point equation.
\end{proof}

We will say that $z,w$ \emph{agree over} $J$ when the restriction
of \eqref{star} to $J$ has a fixed point. This is equality of the
two classes in the pointed set $H^1(J,H)$. In additive notation for
an abelian $H$ it says that $z(g)-w(g)=t-g(t)$ on $J$. In particular
the cocycle $g\mapsto g(v)-v$ represents the trivial class.

\begin{proposition}[Reduction to finite groups]\label{groupreduce}
For a fixed finite $\G$-group $H$, an admissible system can be
realized with this action on the geometric automorphisms of a
reference curve, with all twists and geometric maps split over $L$,
whenever there exist cocycles $z_i$ such that
\[
 i\,R_J\,j\quad\Longleftrightarrow\quad
 z_i,z_j\text{ agree over }J.
\]
Conversely any collection of curves of genus at least two with
all geometric maps split over $L$ and pairwise isomorphic there is
obtained in this way for some $H$ and some action.
\end{proposition}

\begin{proof}
For sufficiency take a reference curve furnished by
Theorem~\ref{bragg} and apply Lemma~\ref{fixed} to all pairs. The
reference curve need not be a label. For the converse choose any
curve of the list as reference $C$. Select $L$-isomorphisms $u_i$
from the other curves to $C$. Under these identifications their
descent actions are
\[
 u_i\sigma_{i,g}u_i^{-1}=z_i(g)\sigma_g .
\]
Composition gives \eqref{coc}, and all the $z_i(g)$ belong to
$H=\Aut(C_L)$. Lemma~\ref{fixed} applies since the geometric
automorphisms of $C$ are all defined over $L$.
\end{proof}

Changing a reference twist changes the $\G$-action on $H$ by inner
automorphisms. For a constant reference group this means that on
an individual twist the automorphism action need no longer be
trivial. The assertion about the full \emph{geometric} group in
Theorem~\ref{main} is invariant under this change.

\subsection{Dependence on the extension}
If $F$ is embedded with $L$ in a common overfield as in
\eqref{image}, the fixed elements of $L$ under $J_F$ are
$L\cap F$. Indeed $LF/F$ is finite Galois and its fixed field is
$F$. Galois correspondence gives
\begin{equation}\label{inter}
 J_F=\Gal(L/L\cap F),\qquad
 [\G:J_F]=[L\cap F:K].
\end{equation}
No finiteness or separability assumption on $F/K$ is required. In
particular extensions linearly disjoint from $L$ preserve the
entire relation over $K$. At the other extreme, the relation over
any field containing a copy of $L$ is universal.

The test by $J_F$ can fail if one takes a field splitting only the
twists and ignores the automorphisms. In subsequent applications
the field is always chosen large enough to split every geometric
map. Conversely, for any finite list of geometrically isomorphic
curves of genus at least two a field of this kind exists. Each of
the finitely many isomorphism schemes is finite \'etale, so one may
take a common finite Galois splitting field.

\section{Permutation actions with prescribed restrictions}\label{marks}

For a finite $\G$-set $X$ and $J\le\G$ put
\[
 m_J(X)=\abs{\{x\in X: gx=x\text{ for every }g\in J\}}.
\]
The integer $m_J(X)$ is the mark of $X$ at $J$. Marks are constant
on conjugate subgroups and additive under disjoint union. We regard a
formal integral linear combination of orbits as a virtual set and
extend the definition of the marks linearly.

\begin{lemma}[Table of marks]\label{table}
Let $\mathcal S$ consist of one representative of each subgroup
conjugacy class of $\G$. The square matrix
\[
 T_{J,U}=m_J(\G/U),\qquad J,U\in\mathcal S,
\]
is nonsingular over $\Q$. Two finite $\G$-sets are isomorphic if
and only if all their marks coincide.
\end{lemma}

\begin{proof}
A coset $gU$ contributes to $T_{J,U}$ if and only if
$g^{-1}Jg\le U$. Thus a nonzero entry implies $|J|\le |U|$,
with equality only on the diagonal. Ordering the subgroups by size
produces a triangular matrix with diagonal entries
\[
 T_{J,J}=\abs{N_\G(J):J}.
\]
They are positive, so the matrix is invertible over $\Q$. Every
finite set with action is a disjoint union of transitive sets.
Its vector of orbit multiplicities in the basis $\G/U$ is therefore
recovered by inverting $T$ on its marks.
\end{proof}

\begin{lemma}[Simultaneous encoding]\label{encode}
For an admissible system there exist finite $\G$-sets $X_i$ of
one common cardinality $n$ such that for every $J\le\G$,
\begin{align}
 i\,R_J\,j
 &\ \Longleftrightarrow\ m_J(X_i)=m_J(X_j)\label{markstep}\\
 &\ \Longleftrightarrow\ X_i|_J\simeq X_j|_J .\label{resstep}
\end{align}
Here $|_J$ denotes restriction of the action.
\end{lemma}

\begin{proof}
For each $J\in\mathcal S$ enumerate the classes of $R_J$ by distinct
integers starting at zero, and let $a_i(J)$ be the number of the
class of $i$. Extend these functions by conjugation. The vectors
$T^{-1}a_i$ have rational entries. Choose a common positive integer
$b$ clearing all denominators. For each $U\in\mathcal S$ let
\[
 c(U)=\max\{0,-\min_{i\in I}(bT^{-1}a_i)(U)\}.
\]
The vector $bT^{-1}a_i+c$ is nonnegative integral and hence describes
the orbit multiplicities of a finite set $X_i$. Its marks are
\[
 m_J(X_i)=b a_i(J)+(Tc)(J).
\]
The correction is the same for all $i$, proving
\eqref{markstep}. In particular the cardinalities agree by
\eqref{R3}. We may add common fixed points, increasing the common
cardinality at will.

Suppose $i\,R_J\,j$. If $U\le J$, then $i\,R_U\,j$ by
\eqref{R2}, so the marks agree at $U$. Restricting to $J$ and
applying Lemma~\ref{table} to that group now gives an equivariant
bijection. This checks even those subgroups of $J$ that are conjugate
in $\G$ but not in $J$. Conversely an equivariant bijection on
restriction preserves the $J$-fixed points.
\end{proof}

The use of all the relations below $J$ is essential. For unrelated
$\G$-sets equality of a single mark does not determine isomorphism
on $J$. For example, over a group of order four with two different
subgroups of index two the corresponding two transitive sets have
no global fixed points and are not isomorphic.

\begin{proof}[Proof of Theorem~\ref{main} for symmetric groups]
Choose bijections from the $X_i$ to $\{1,\ldots,n\}$ and let
\[
 \rho_i:\G\longrightarrow S_n
\]
be their permutation representations. Take $n\ge3$ by adding common
fixed points if necessary. Give $S_n$ the trivial $\G$-action.
The $\rho_i$ are then cocycles, and their agreement over $J$ means
that there exists $u\in S_n$ with
\[
 u\rho_j(g)=\rho_i(g)u\qquad(g\in J).
\]
This is exactly the existence of the equivariant bijection in
\eqref{resstep}. Proposition~\ref{groupreduce} proves the assertion.
The value of $n$ involves only $\G$ and the relations.
\end{proof}

\subsection{Passing to a simple group}
If one merely restricts a conjugacy problem to the alternating group,
a class can split. It is useful here to arrange uniform control of
the parity of an intertwiner, regardless of the subgroup tested.

\begin{proof}[Proof of Theorem~\ref{main} for simple groups]
Replace $X_i$ by
\[
 Y_i=X_i\amalg X_i\amalg\{a,b\}
\]
where $a,b$ are fixed by $\G$. The doubled representation has even
sign on every group element. Its marks are $2m_J(X_i)+2$ and
therefore have the same equality relations as those of $X_i$.
For an equivalent pair on restriction to $J$, an equivariant
bijection can be made even by postcomposing, if necessary, with the
transposition of $a$ and $b$ in the target. The equivalence in
\eqref{resstep} is now exactly conjugacy inside $A_{2n+2}$.
Take $n\ge2$ so this alternating group is nonabelian simple
\cite{isaacs}. Use the trivial action on it and apply
Proposition~\ref{groupreduce}.
\end{proof}

\subsection{One action for several tests}
Given subgroups $U_1,\ldots,U_s$ of $\G$, one can in particular
ask for curves $C_0,\ldots,C_s$ with
\[
 (C_j)_F\simeq(C_0)_F
 \quad\Longleftrightarrow\quad L^{U_j}\hookrightarrow F
 \qquad(1\le j\le s).
\]
To obtain them, declare that $0$ and the indices for which $J$
fixes a point in $\G/U_j$ form one class at $J$. All remaining
indices are singleton classes. Decreasing $J$ can only enlarge
the class of $0$, and the relation at $1$ is universal. The
construction proves more than the displayed conditions. Two
different indices $a,b>0$ become equivalent exactly when both
tests pass, even when the embeddings of the two fields can be
chosen in several ways.

For example, take two distinct quadratic fields $M_1,M_2$ over a
number field and $L=M_1M_2$. The extensions over which $C_1$ and
$C_2$ become isomorphic in this construction are precisely those
containing a copy of $L$. In contrast, two labels alone can realize
the disjunction of the very same two tests. This distinction between
requiring one field and requiring both will occur again in
Section~\ref{abelsec}.

\section{Minimal isomorphism fields}\label{fieldssec}
We first verify the elementary embedding test in arbitrary
characteristic.

\begin{lemma}\label{cosets}
If $U\le\G$ and $M=L^U$, then for any $F/K$,
\[
 M\hookrightarrow F\quad\Longleftrightarrow\quad
 (\G/U)^{J_F}\ne\varnothing .
\]
\end{lemma}

\begin{proof}
The cosets index the embeddings of $M$ into $L$. Every embedding
in an algebraic closure of $F$ has image in the chosen copy of $L$
by normality. The coset $gU$ is fixed exactly when
$J_F\le gUg^{-1}$, or $g(M)\subseteq L^{J_F}=L\cap F$. This is
the required condition on the image.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{fields}]
Take a Galois closure $L$ containing copies of all $M\in\mathcal M$,
and set $U_M=\Gal(L/M)$. For two labels use the universal relation
at $J$ if some $\G/U_M$ has a $J$-fixed point, and the diagonal
relation otherwise. A fixed point remains fixed upon restriction.
Conjugating the subgroup transports its fixed points, and the trivial
subgroup fixes the whole nonempty coset set. Theorem~\ref{main}
in its symmetric form and Lemma~\ref{cosets} give the equivalence
in the corollary.

If $F$ is minimal, it must equal the image of some $M$ under an
embedding. Conversely suppose $M$ is minimal in the list under
embedding. If a proper subfield containing $K$ were an isomorphism
field, it would itself contain the image of some listed extension
of smaller degree, contradicting minimality. This proves both
directions.
\end{proof}

\begin{corollary}\label{anti}
Among pairs of geometrically isomorphic curves of common genus at
least two over $K$, the possible sets of minimal isomorphism fields
up to $K$-isomorphism are precisely the nonempty finite antichains
of finite separable extensions under embedding.
\end{corollary}

\begin{proof}
By Lemma~\ref{etale} the isomorphism scheme is a nonempty finite
disjoint union of spectra of finite separable extensions. It has an
$F$-point exactly when one of the residue fields embeds into $F$.
Removing larger fields that contain a copy of a smaller one gives
the antichain. The converse follows from Corollary~\ref{fields}.
\end{proof}

It would be stronger to prescribe the entire isomorphism scheme,
including multiplicities of isomorphic residue fields among its
components. We do not do so. The scheme is a torsor under the
automorphism scheme. After a splitting field is chosen its size is
the group order, and the Galois permutations act by translations
composed with automorphisms. Corollary~\ref{anti} prescribes the
extension fields admitting a point.

\subsection{Linearly disjoint extensions}
Let $E_1,E_2$ be linearly disjoint finite extensions of $K$, both
of degree greater than one. Neither admits an embedding into the
other. Indeed $E_1\otimes_K E_2$ is a field. An embedding
$E_1\to E_2$ would induce a $K$-algebra map to $E_2$, necessarily
injective, from a field of degree $[E_1:K][E_2:K]$.
Interchanging the indices gives the other exclusion.

\begin{corollary}[The separable case of {\cite[Question 1.14]{gghz}}]
For nontrivial linearly disjoint finite separable extensions
$E_1,E_2$ over any field $K$, one can realize exactly $E_1,E_2$
as the minimal isomorphism fields up to embedding. The two curves
can have arbitrarily large common genus.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{anti} to the antichain just established.
\end{proof}

If one extension is trivial and the other is not, no pair can have
both as minimal isomorphism fields. If both are trivial the curves
must already be isomorphic. For the nontrivial separable case no
coprimality hypothesis on the degrees is used. In fact the argument
only needs incomparability under embedding. Two distinct subfields
of a fixed closure that are isomorphic over $K$ give just one test.

\subsection{Why inseparability matters}
Finite \'etaleness already implies that a purely inseparable field
extension cannot create the first isomorphism in genus at least two.
To disprove a universal assertion that also permits small genera,
we choose a base over which no two nonisomorphic curves can become
geometrically isomorphic.

\begin{proposition}\label{insepar}
There exists a field $K$ with two linearly disjoint purely
inseparable extensions of the same prime degree, neither of which
is a minimal isomorphism field for any pair of curves.
\end{proposition}

\begin{proof}
Take a prime $p\ge5$ and let $K$ be a separable closure of
$k=\F_p(s,t)$, with $s,t$ algebraically independent. In $k$ the
monomials $s^i t^j$, $0\le i,j<p$, form a basis over $k^p$, as is
seen by sorting exponents modulo $p$ first in polynomials and then
clearing denominators. Thus
\[
 [k(s^{1/p},t^{1/p}):k]=p^2.
\]
Separable and purely inseparable extensions are linearly disjoint
\cite{stacks}. This applies to each finite separable subextension
and hence to $K/k$. The two single-root extensions of $K$ therefore
have degree $p$ and their compositum has degree $p^2$.

Over a separably closed field every nonempty smooth scheme of
finite type has a rational point. Indeed a nonempty open admits
an \'etale map to affine space. Its image contains a rational point
by openness and infinitude of the base. The nonempty \'etale fibre
over such a point has a rational point.

For genus at least two the isomorphism assertion follows at once
from Lemma~\ref{etale}. For genus zero and one the curves themselves
have rational points by smoothness. A genus-zero curve with a point
is the projective line, by Riemann--Roch. For genus one, choose the
points as origins. A geometric isomorphism can be translated over
the algebraic closure to preserve the origins. The scheme of such
pointed isomorphisms is finite \'etale. To see this, use the complete
linear system of three times the origin in the proof of
Lemma~\ref{etale}, requiring the origin to be preserved. Its
infinitesimal automorphisms are vector fields vanishing at the
origin, hence zero by degree. This proves descent of the existence
of a pointed isomorphism. Consequently the curves were already
isomorphic over $K$ in all cases.
\end{proof}

Over the separably closed base in this example even a connected
smooth proper curve in the convention of \cite{gghz} is geometrically
connected. Extending to an algebraic closure is purely inseparable
and preserves connectedness. Smoothness then gives geometric
integrality. Thus enlarging the convention in that way does not
remove the counterexample.

\section{How many letters are needed?}\label{sizes}
We quantify the symmetric-group construction. Its degree is the
number of letters in the set acted on, distinct from the order of
the geometric automorphism group. Throughout this section we
minimize over permutation actions with constant reference group.
We make no minimal-genus assertion.

\subsection{Inverting one column}
For subgroups $V\le U$ let $\mu(V,U)$ be the M\"obius function of
the subgroup lattice. We use the normalization
\[
 \sum_{V\le W\le U}\mu(W,U)=
 \begin{cases}
 1& V=U,\\
 0& V<U .
 \end{cases}
\]
The signed inversion on a finite partially ordered set is recalled
in \cite{rota,stanley}. The sum here runs over all intermediate
subgroups, without passage to conjugacy classes.

For $U\le\G$ consider the rational virtual set
\begin{equation}\label{idempotent}
 e_U=\frac{1}{|N_\G(U)|}
       \sum_{V\le U}|V|\mu(V,U)[\G/V].
\end{equation}
This is the Gluck--Yoshida formula \cite{gluck,yoshida,bouc}. Each
fixed coset contributes $|V|$ possible representatives, so that
\begin{align*}
 m_J(e_U)
 &=\frac1{|N_\G(U)|}
    \sum_{V\le U}\mu(V,U)\abs{\{g:g^{-1}Jg\le V\}}\\
 &=\frac{\abs{\{g:g^{-1}Jg=U\}}}{|N_\G(U)|}.
\end{align*}
This ratio is one when $J$ and $U$ are conjugate and zero otherwise.
It follows that $|\G|e_U$ is an integral virtual set with marks
zero off the class of $U$ and with mark $|\G|$ there.

Let $V=\sum_{T\in\mathcal S}b_T[\G/T]$ be an integral virtual set.
Its positive and negative parts $V^+$ and $V^-$ are the actual sets
obtained from the positive and negative coefficients in this unique
orbit expansion. Thus $V=[V^+]-[V^-]$. If $m_1(V)=0$ their sizes
agree and equal
\begin{equation}\label{mass}
 \frac12\sum_{T\in\mathcal S}|b_T|[\G:T].
\end{equation}
Cancellation of common orbits shows that this is the least size of
two sets whose difference equals $V$.

\begin{proposition}[A uniform size bound]\label{sizebound}
Put $c_U=\abs{I/R_U}$. The symmetric-group construction admits a
common degree $n$ at most
\begin{equation}\label{sizeformula}
 3+\frac{|\G|}{2}
 \sum_{\substack{U\in\mathcal S\\ U\ne1}}
 (c_U-1)[\G:N_\G(U)]\sum_{V\le U}|\mu(V,U)|.
\end{equation}
\end{proposition}

\begin{proof}
For each $U\ne1$ use $E_U=|\G|e_U$. The bound on the common size
of its two parts in \eqref{mass} follows by using the triangle
inequality before grouping together the orbit terms of
\eqref{idempotent}. Each summand with index $V$ contributes at
most
\[
 \frac{|\G|}{2|N_\G(U)|}|V|\,|\mu(V,U)|[\G:V]
 =\frac{|\G|}{2}[\G:N_\G(U)]|\mu(V,U)|.
\]
Number the classes of $R_U$ from $0$ to $c_U-1$. A label with
class number $a$ receives $a$ copies of $E_U^+$ and $c_U-1-a$
copies of $E_U^-$. This contribution has the same size for every
label. Differences of marks occur only on the conjugacy class of
$U$, where different class numbers give different values. Take
the disjoint union over $U$ and add three common fixed points.
The restriction argument of Lemma~\ref{encode} applies to these sets.
\end{proof}

\subsection{The relation that separates only at the top}
Suppose $\G\ne1$. Consider $r\ge2$ labels, all equivalent over
every proper subgroup of $\G$ and pairwise inequivalent over
$\G$ itself. Thus any nontrivial intermediate extension of $K$
inside $L$ identifies all the curves, and none of the identifications
descend to $K$.

Write $a_\G$ for the smallest positive integer for which $a_\G e_\G$
has integral coefficients. This integer exists by
\eqref{idempotent}. It is recovered by clearing denominators
\emph{after} collecting conjugate subgroups. Put
\[
 E=a_\G e_\G,\qquad m_\G=|E^+|=|E^-|.
\]

\begin{theorem}[Exact cost of separating only at the top]\label{cost}
The least common cardinality of $r$ permutation sets realizing this
restriction pattern is $(r-1)m_\G$, where
\begin{equation}\label{mg}
 m_\G=\frac{a_\G}{2}\sum_{V\le\G}|\mu(V,\G)|.
\end{equation}
\end{theorem}

\begin{proof}
The differences of any two realizing sets vanish at all proper
subgroups. By invertibility of the marks they are rational multiples
of $e_\G$. The multiplier is their difference of $\G$-marks and
is therefore integral. All integers giving integral multiples of
$e_\G$ form the additive subgroup $a_\G\Z$. The largest and smallest
of $r$ distinct marks in a common residue class differ by at least
$(r-1)a_\G$. Those two sets alone must have common size at least
$(r-1)m_\G$ by \eqref{mass}.

Conversely the $r$ sets
\[
 jE^+\amalg (r-1-j)E^-\qquad(0\le j<r)
\]
have exactly the stated pattern. The notation denotes disjoint
copies. Distinct marks at $\G$ separate the sets, and for every
proper subgroup all marks of the restrictions agree. Finally
conjugate $V$ give identical $\mu(V,\G)$, so no cancellation occurs
on collecting conjugate terms in \eqref{idempotent}. Equality in
the computation of \eqref{mass} gives \eqref{mg}.
\end{proof}

\begin{example}[Cyclic splitting group]\label{cycliccost}
If $\G$ is cyclic of order $N>1$, let $\omega(N)$ count its distinct
prime factors. The subgroup of index $d$ has M\"obius value the
ordinary integer M\"obius function $\mu_{\Z}(d)$. Its coefficient
in $e_\G$ is $\mu_{\Z}(d)/d$, so
\[
 a_\G=\rad(N)=\prod_{p\mid N}p,\qquad
 m_\G=2^{\omega(N)-1}\rad(N).
\]
Indeed only squarefree $d$ occur with nonzero coefficient, and
there is one subgroup for each such divisor. The cost is independent
of the exponents of the primes. For order six and two labels one
can take six fixed letters and one orbit of size six on one side,
and three orbits of size two and two of size three on the other.
The sizes are both twelve. Restriction to either nontrivial proper
subgroup gives the same permutation set on both sides.
\end{example}

\begin{example}[Elementary abelian splitting group]
Let $\G$ have dimension $a\ge1$ over $\F_p$. For a subspace $V$ of
codimension $j$ the M\"obius value is
\[
 \mu(V,\G)=(-1)^j p^{\binom j2}.
\]
For clarity let $ \genfrac{[}{]}{0pt}{}{a}{j}_p$ denote the number of $j$-dimensional
subspaces in dimension $a$, also the number of codimension-$j$
subspaces by duality. The generating identity
\[
 \sum_{j=0}^a \genfrac{[}{]}{0pt}{}{a}{j}_p p^{\binom j2} t^j
 =\prod_{i=0}^{a-1}(1+p^i t)
\]
follows by induction. Separate subspaces lying in a fixed hyperplane
from the others, whose intersection with it has dimension $j-1$.
For each such intersection the number of choices is $p^{a-j}$.
Evaluation at $-1$ in each quotient gives the M\"obius formula
by its defining recursion.

The coefficient at codimension $j$ in $e_\G$ is
$(-1)^j p^{\binom j2-j}$. The least exponent is $-1$, attained at
$j=1$ and also at $j=2$ if available. Consequently $a_\G=p$.
Evaluation at $t=1$ gives
\[
 m_\G=\frac p2\prod_{i=0}^{a-1}(1+p^i)
      =p\prod_{i=1}^{a-1}(1+p^i).
\]
For $a=2$ this is $p(p+1)$. The two sides are the regular set
together with $p$ fixed points, and the union of the transitive
sets of size $p$ for the $p+1$ lines. Their ordinary characters
agree. Equality on all proper subgroups is automatic here from
cyclic character tests since every proper subgroup is cyclic. For
larger $a$ one has to impose agreement also on noncyclic subgroups.
\end{example}

\subsection{Relations at selected subgroups}
For a single pair let $\mathcal B$ consist of the minimal subgroups
where equivalence fails, up to conjugacy. One need use only these
coordinates. Namely, set
\[
 V=\sum_{U\in\mathcal B}|\G|e_U.
\]
No such $U$ is trivial. Hence $V^+$ and $V^-$ have the same size.
Their restrictions to $J$ are isomorphic precisely when every mark
of the difference at subgroups of $J$ is zero. This happens if and
only if $J$ contains no conjugate of a member of $\mathcal B$.
The same principle applies to several labels provided the tested
subgroups distinguish every pair where needed. We will use a binary
version of this observation for groups much smaller in derived length
than symmetric groups.

\section{Supersolvable metabelian automorphism groups}\label{meta}
The purpose of this section is to distinguish a subgroup $Q$ from
all its proper subgroups using two cocycles with values in a
supersolvable metabelian group. Here metabelian means that the
commutator subgroup is abelian. Supersolvable means that the group
has a normal series with all terms normal in the entire group and
all factors cyclic of prime order. No invariance of that series
under the external Galois action is required.

\subsection{A class testing a prime divisor of an index}
Let $Q$ be any nontrivial finite group. For a prime $p\mid |Q|$
consider the disjoint union
\[
 \Omega_p=\coprod_{\substack{R\le Q\\p\mid [Q:R]}}Q/R.
\]
One may take one subgroup per conjugacy class in the union. The
index of $1$ shows that it is nonempty. Let
\[
 V_p=\F_p[\Omega_p],\qquad
 A_p=\ker\bigl(\varepsilon:V_p\longrightarrow\F_p\bigr)
\]
where the augmentation $\varepsilon$ sums the coefficients. Give
$V_p$ the permutation action. Choose a basis vector $e_p$ and put
\begin{equation}\label{aug}
 c_p(g)=g e_p-e_p\qquad (g\in Q).
\end{equation}
The differences are in $A_p$ and satisfy the additive version of
\eqref{coc}. Cohomologically this is the connecting class of $1$
for the augmentation sequence \cite{brown}. Replacing $e_p$ by
any other vector of augmentation one changes $c_p$ by a coboundary.

\begin{lemma}\label{indexlem}
For $S\le Q$ the restriction of $c_p$ to $S$ is trivial in
$H^1(S,A_p)$ exactly when $p\mid[Q:S]$.
\end{lemma}

\begin{proof}
The triviality means that there is $a\in A_p$ with
$g e_p-e_p=g a-a$ for all $g\in S$. Thus $e_p-a$ is an invariant
vector of augmentation one, and the equivalence with existence of
such a vector is reversible. If $p\mid[Q:S]$, the summand $Q/S$
has an $S$-fixed point. Its basis vector does the job, and replacing
$S$ in the list by a conjugate has the same effect.

If $p\nmid[Q:S]$, the group $S$ contains a Sylow $p$-subgroup
$P$ of $Q$. It has no fixed point on any summand since such a
point would place $P$ inside a conjugate of $R$ of index divisible
by $p$. Every $P$-orbit thus has size divisible by $p$. A $P$-invariant
vector has constant coefficients on each orbit, so its augmentation
is zero. This applies in particular to every $S$-invariant vector.
\end{proof}

When $Q$ is a $p$-group one can already use this single cocycle
and zero to distinguish $Q$ from every proper subgroup. When $|Q|$
has several prime factors, taking the product of the classes would
require \emph{every} prime to divide the index for the restriction to
vanish. The desired condition involves \emph{some} prime. The
following parity argument changes the quantifier.

\subsection{Two cocycles and a parity constraint}
Let $\Pi$ be the set of prime divisors of $|Q|$ and let
\[
 B=\left\{(b_p)_{p\in\Pi}\in\F_2^\Pi:
                  \sum_{p\in\Pi}b_p=0\right\}.
\]
On $A=\prod_{p\in\Pi}(A_p\oplus A_p)$ let $B$ interchange the two
copies in coordinate $p$ when $b_p=1$. Define
\[
 H_Q=A\rtimes B,\qquad
 (a,b)(a',b')=(a+b(a'),b+b').
\]
The diagonal action of $Q$ on $A$ commutes with all interchanges.
It extends to $H_Q$ acting trivially on $B$.

\begin{lemma}\label{ss}
The group $H_Q$ is supersolvable and metabelian.
\end{lemma}

\begin{proof}
The quotient by the abelian subgroup $A$ is abelian, proving the
second assertion. To refine $A$ into normal factors, consider one
prime at a time. For any $p$, the diagonal copy of $A_p$ is
fixed pointwise by the interchange, and on the quotient by the
diagonal the interchange acts by $-1$ via the difference of the
coordinates. This description works in characteristic two as well.
All flags in the diagonal and in its quotient are invariant under
$B$. Choosing complete flags and taking inverse images gives the
required normal factors of order $p$. Adding a flag for the quotient
$B$ completes the normal series.
\end{proof}

Fix $p_0\in\Pi$. Take the $A$-valued cocycle $z$ whose coordinates
are $(c_p,0)$, and obtain $w$ by interchanging just the two entries
at $p_0$. Both give $H_Q$-valued cocycles since the $B$-components
are zero.

\begin{proposition}\label{proper}
The two cocycles $z,w$ agree over $S\le Q$ if and only if $S<Q$.
\end{proposition}

\begin{proof}
The comparison equation for a prospective fixed point $t=(a,b)$
is $t w(g)=z(g)g(t)$, hence
\begin{equation}\label{swap}
 z(g)-b(w(g))=a-g(a)\qquad(g\in S).
\end{equation}
For each $p$ with $p\nmid[Q:S]$, Lemma~\ref{indexlem} gives a
nonzero class in $H^1(S,A_p)$. In that pair of components the
classes $(c_p,0)$ and $(0,c_p)$ differ, so \eqref{swap} forces
$b_p=1$ if $p=p_0$ and $b_p=0$ otherwise. For a prime dividing
$[Q:S]$ the two classes are zero and either choice of $b_p$ permits
a solution in the $p$-component of $a$.

When $S=Q$ all entries are forced and their sum is odd. If $S<Q$
at least one prime divides the index. One can set a free entry to
make the parity even, and choose $a$ component by component. This
also covers $|\Pi|=1$, when $B$ is trivial.
\end{proof}

For instance let $Q$ have order $6$, with $p_0=2$. A subgroup of
index two leaves the interchange at $2$ free, so that both interchanges
can be zero. A subgroup of index three forces the interchange at
$2$, but permits one at $3$ as well. The two subgroups need different
intertwiners. This is compatible with failure over $Q$ because no
single pair of interchanges meets both requirements.

\subsection{Extending a subgroup test to the full group}
Suppose now $Q\le\G$. We recall the coinduction construction explicitly
to keep track of restrictions to subgroups that do not lie in $Q$.
Write $D=\G/Q$ and choose representatives $r_u$ with $r_u Q=u$.
Put
\[
 k(g,u)=r_{gu}^{-1}g r_u\in Q.
\]
The identity
\begin{equation}\label{kind}
 k(gg',u)=k(g,g'u)k(g',u)
\end{equation}
follows by insertion of $r_{g'u}r_{g'u}^{-1}$.

Let $H$ be any finite $Q$-group. On $\widetilde H=H^D$ define a
$\G$-action and a lift of any cocycle $z:Q\to H$ by
\begin{equation}\label{coinduce}
 (g h)_{gu}=k(g,u)(h_u),\qquad
 \widetilde z(g)_{gu}=z(k(g,u)).
\end{equation}
The first formula specifies an automorphism for each $g$, and
\eqref{kind} gives the action law. In the second formula the
$gg'u$-component of $\widetilde z(gg')$ is
\[
 z(k(g,g'u))\,k(g,g'u)\bigl(z(k(g',u))\bigr),
\]
as required. This is the degree-one construction associated to
Shapiro's lemma. We only need its following orbitwise form.

\begin{lemma}\label{restrict}
Let $J\le\G$. The lifted cocycles $\widetilde z,\widetilde w$ agree
over $J$ exactly when $z,w$ agree over every subgroup
\[
 S_u=Q\cap r_u^{-1}Jr_u
\]
for one representative $u$ per $J$-orbit on $D$.
\end{lemma}

\begin{proof}
Use the original action $*$ of $Q$ on $H$ from \eqref{star}. A
point of $\widetilde H$ is fixed for the lifted comparison over $J$
exactly when
\[
 t_{gu}=k(g,u)*t_u\qquad(g\in J,\ u\in D).
\]
The stabilizer of $u$ maps onto $S_u$ by conjugation with $r_u$,
so $t_u$ must be fixed under $S_u$. Conversely start with one such
fixed value in each orbit and define the others by the displayed
formula. Two choices of $g$ sending $u$ to the same coset differ on
the right by a stabilizer element. Equation \eqref{kind} and the
fixed-point property show that the resulting value is independent of
the choice. The same identity gives all the required equations after
propagation.
\end{proof}

Use $H_Q$ and the two cocycles from Proposition~\ref{proper}.
The lifted cocycles agree precisely when $J$ contains no conjugate
of $Q$. Indeed the failure condition $S_u=Q$ means
$r_u Q r_u^{-1}\le J$. This holds at one point of an orbit if and
only if it holds at every point of that orbit.

\subsection{Assembling the tests}
\begin{proof}[Proof of Theorem~\ref{main} for metabelian groups]
For each representative $Q\ne1$ of a subgroup conjugacy class,
choose a binary encoding of the $c_Q=|I/R_Q|$ classes using
\[
 b_Q=\lceil\log_2 c_Q\rceil
\]
bits. A single class uses no bits. For each bit take one copy of
$H_Q^{\G/Q}$ with its induced action. Assign to label $i$ either
$\widetilde z$ or $\widetilde w$ according to its class bit. Use
the product of all these groups and the coordinatewise cocycles.
The empty product is allowed.

A comparison equation on the product is solvable exactly when it
is solvable in every factor. Thus two labels agree over $J$ exactly
when their class bits are equal for every $Q$ having a conjugate
inside $J$. If $i\,R_J\,j$ this follows from \eqref{R1} and
\eqref{R2}. Conversely, testing the representative of $J$ suffices
to recover $R_J$, with the universal cases automatic.

Finite direct products of supersolvable metabelian groups remain
supersolvable and metabelian, by taking normal series one factor
at a time. The external action in \eqref{coinduce} does not change
the underlying abstract product. Its order is
\[
 \prod_{\substack{Q\in\mathcal S\\ Q\ne1}}
 \left(2^{|\Pi_Q|-1}
   \prod_{p\mid |Q|}p^{2(|\Omega_{Q,p}|-1)}\right)^{[\G:Q]b_Q},
\]
where $\Pi_Q$ and $\Omega_{Q,p}$ denote the prime set and the
permutation set in the construction for $Q$. In particular this
order does not depend on the genus bound. Applying
Proposition~\ref{groupreduce} finishes the proof.
\end{proof}

Only representatives witnessing a minimal failure for some pair
are necessary. Indeed if two labels disagree at $J$, choose a
subgroup of $J$ minimal for their failure. The corresponding class
codes differ and the induced comparison detects the failure over
$J$. Deleting all other representatives therefore preserves the
system. For two labels this gives one factor per member of the set
$\mathcal B$ at the end of Section~\ref{sizes}.

\section{Abelian and nilpotent automorphisms}\label{abelsec}

For an admissible system the inclusion from left to right in
\eqref{syltest} always holds. The converse says that agreement over
one Sylow subgroup at each prime forces agreement over the whole
subgroup. We need both a restriction theorem and a way to realize
the prescribed local agreements without creating unintended ones.

\subsection{Necessity for abelian coefficients}
For a finite group $J$ acting on a finite abelian group $A$, the
usual restriction and corestriction identity \cite{brown,serre}
gives injection of $H^1(J,A)$ into the product of the first cohomology
groups of Sylow subgroups. Here is the fixed-point proof.

\begin{lemma}\label{orbitavg}
For an affine action of $J$ on a finite abelian group $A$, suppose
that for every $p\mid |J|$ some Sylow $p$-subgroup fixes a point.
Then $J$ fixes a point.
\end{lemma}

\begin{proof}
Write $A=\prod_\ell A_\ell$ as the product of its primary components.
Each is characteristic, so the affine action induces an affine action
on each quotient coordinate. For a fixed $\ell$ let $P$ be a Sylow
$\ell$-subgroup of $J$, allowing $P=1$, and let $v\in A_\ell$ be
fixed by $P$. Its orbit $\mathcal O$ has size $m$ prime to $\ell$.
Multiplication by $m$ is an automorphism of $A_\ell$. The point
\[
 v_0=m^{-1}\sum_{v'\in\mathcal O}v'
\]
is fixed by every element of $J$. Indeed if the element acts by
$v'\mapsto a+\alpha(v')$, applying it to all summands changes the
sum to $ma+\alpha(\sum v')$, which equals the original sum.
Combining the points for all $\ell$ proves the assertion.
\end{proof}

When $H$ is abelian, \eqref{star} is precisely an affine action.
Lemma~\ref{orbitavg} proves the missing inclusion in
\eqref{syltest}. In particular, if a pair becomes isomorphic over
extensions whose degrees have gcd one, then it is already isomorphic
over $K$ in this setting. For each prime divisor $p$ of $|\G|$,
choose an extension of degree prime to $p$ from the list. By
\eqref{inter} its group $J_F$ has index prime to $p$ and contains a
Sylow $p$-subgroup. The hypothesis of the lemma follows.

\subsection{Sufficiency using only prime-power subgroups}
\begin{proof}[Proof of the abelian assertion of Theorem~\ref{abel}]
Necessity is proved above. Suppose now that \eqref{syltest} holds.
Use the construction of Section~\ref{meta} only for nontrivial
$p$-subgroups $Q$ of $\G$, for all primes $p$. For such $Q$,
take just the additive $\F_p$-module $A_p$ from
Lemma~\ref{indexlem} and the pair of cocycles $0,c_p$. They agree
on all proper subgroups of $Q$ and fail to agree on $Q$.
Lemma~\ref{restrict} then distinguishes containment of a conjugate
of $Q$. Binary encoding as before gives a product of elementary
abelian groups. Its comparison test at $J$ says that the labels are
equivalent at every $p$-subgroup of $J$.

Every such subgroup lies in a Sylow subgroup of $J$, so by
admissibility the test is equivalent to agreement at the Sylow
subgroups. Conversely those Sylow subgroups themselves occur among
the tests whenever they are nontrivial and the corresponding relation
has more than one class. The conjugacy of the Sylow subgroups and
\eqref{syltest} now give exactly $R_J$. Apply
Proposition~\ref{groupreduce}.
\end{proof}

There is a variant with a prescribed set of allowed primes.
For a set of primes $\Pi$ the test becomes
\begin{equation}\label{allowed}
 R_J=\bigcap_{p\in\Pi,\ p\mid |J|} R_{P_p}.
\end{equation}
It characterizes realization with an abelian group whose order is
supported on $\Pi$. Indeed the proof of Lemma~\ref{orbitavg} only
needs fixed points at primes dividing the order of the coefficient
group. Conversely discard the other primes in the construction.
In particular an elementary abelian $p$-group suffices precisely when
the relation at each $J$ is already the relation at its Sylow
$p$-subgroup, with $P_p=1$ if $p\nmid |J|$.

\subsection{Necessity for nilpotent groups}
We include the torsor form of the nilpotent fixed-point argument,
a special case of \cite{burkhart}. It avoids choosing any averaging
operation on a noncommutative group.

\begin{lemma}\label{coprime}
Let a finite group $D$ of order prime to $p$ act on a torsor $T$
under a finite $p$-group $U$. Assume that the action is compatible
with an action by automorphisms on $U$. Then $D$ fixes a point of $T$.
\end{lemma}

\begin{proof}
Take the torsor action on the left, so $g(u t)=g(u)g(t)$. Induct
on $|U|$. For $U=1$ the point is unique. Otherwise $Z=Z(U)$ is
nontrivial and characteristic. The set $Z\backslash T$ is a torsor
under $U/Z$ with the corresponding $D$-action. By induction it has
a fixed point. Its fibre is a $D$-stable torsor under the abelian
$p$-group $Z$. Choosing any origin makes the action affine, so we
may average an orbit as in Lemma~\ref{orbitavg}, since every orbit
has size prime to $p$.
\end{proof}

\begin{proposition}\label{nil}
Suppose $J$ and $H$ are finite nilpotent groups. If the comparison
action \eqref{star} for two cocycles over $J$ has a fixed point for
each Sylow subgroup of $J$, it has a $J$-fixed point.
\end{proposition}

\begin{proof}
The Sylow factors $H_p$ are characteristic and $H$ is their direct
product. Project the comparison action to $H_p$ and denote its
underlying set by $T$. The action is compatible with left
translations for the automorphism action
\[
 \alpha_g(h)=z_p(g)g(h)z_p(g)^{-1}.
\]
Indeed $g*(ht)=\alpha_g(h)(g*t)$ and \eqref{coc} gives the
action law for $\alpha$. Let $P$ be the Sylow $p$-subgroup of $J$.
It is normal by nilpotence and $T^P$ is nonempty. This set is a
torsor under
\[
 U=\{h\in H_p:\alpha_g(h)=h\text{ for all }g\in P\}.
\]
For if $t_1,t_2$ are fixed then $t_2t_1^{-1}\in U$, and every
element of $U$ sends fixed points to fixed points. Normality of $P$
shows that $T^P$ and $U$ are stable under $J$. On both of them the
actions factor through the prime-to-$p$ quotient $J/P$. Apply
Lemma~\ref{coprime}. Combining over $p$ yields a $J$-fixed point
of the original comparison action.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{abel}]
Every subgroup of a finite nilpotent group is nilpotent, so
Proposition~\ref{nil} proves necessity for every $J\le\G$ when
the splitting group is nilpotent. The abelian construction already
gives sufficiency.
\end{proof}

The argument actually requires only normality of the Sylow subgroups
corresponding to prime divisors of $|H|$ in each tested $J$. Thus
when these Sylow subgroups are normal in $\G$ one can use the same
proof. Indeed the intersection of a normal Sylow subgroup of $\G$
with $J$ is a normal Sylow subgroup of $J$.

\subsection{An interpretation in terms of minimal fields}
For a pair let $\mathcal U$ be the family of subgroups where the
curves are isomorphic. It is closed under conjugacy and passage to
subgroups. The following reformulation can be used without first
enumerating all the relations for the other labels.

\begin{corollary}\label{minimalfailure}
For an admissible system, abelian realization is possible if and only
if, for every pair, every subgroup minimal outside its family
$\mathcal U$ is of prime-power order.
\end{corollary}

\begin{proof}
If a minimal failure $J$ has order divisible by two distinct primes,
all its Sylow subgroups are proper, contradicting \eqref{syltest}.
Conversely, if $J$ fails, it contains a minimal failure. If the
latter is a $p$-group it lies in a Sylow $p$-subgroup of $J$, which
also fails. Thus \eqref{syltest} holds for every pair.
\end{proof}

For the antichain in Corollary~\ref{anti}, take a finite Galois
closure $L$ of the compositum. Its subgroups $J$ in $\mathcal U$
are exactly the ones lying inside conjugates of the subgroups
fixing the prescribed fields. Minimal failures in the corollary
are therefore a finite test on the original extension data.

One might worry that using a larger Galois closure for the geometric
automorphisms could evade the obstruction. In fact \eqref{syltest}
is unchanged by inflation. Let $\pi:\G'\twoheadrightarrow\G$ be
a surjection and put $R'_{J'}=R_{\pi(J')}$. A Sylow $p$-subgroup
of $J'$ maps onto a Sylow $p$-subgroup of $\pi(J')$ by counting
$p$-parts, possibly with trivial image. This proves one implication.
For the other, use $J'=\pi^{-1}(J)$ for every $J$. Since extra primes
give the universal relation, the tests coincide. This also proves
that if two descriptions give the same isomorphism fields over all
extensions, then the abelian obstruction agrees for them after
taking a common Galois splitting field.

\section{A quaternion example and its fields}\label{example}
The nilpotence assumption on the splitting group in
Theorem~\ref{abel} cannot simply be dropped. We give explicit
descent data. The group phenomenon is failure of Sylow detection
for general nonabelian first cohomology. Compare the hypotheses
in \cite{losey,burkhart}.

Write $H=Q_8=\{\pm1,\pm i,\pm j,\pm k\}$ with $ij=k$,
$jk=i$, $ki=j$, and $i^2=j^2=k^2=-1$. Let $\G=S_3$ act by
the signed permutations
\[
 g(e_a)=\operatorname{sgn}(g)e_{g(a)},\qquad
 (e_1,e_2,e_3)=(i,j,k),
\]
fixing the centre. These are automorphisms. For instance a reversal
of cyclic order in the subscripts introduces exactly the minus sign
needed in the product of two distinct units. The signs multiply
under composition.

Take the trivial cocycle and the cocycle
$z(g)=\operatorname{sgn}(g)$ with values in the centre.
The comparison action with the trivial cocycle is
\[
 g*t=\operatorname{sgn}(g)g(t).
\]
On the six noncentral elements it is the unsigned permutation of
the three units and its copy on their negatives. It permutes the
two central elements by sign. Hence no element is fixed by $\G$.
A subgroup of order three fixes the two central elements and a
transposition fixes the positive and negative units corresponding
to its fixed subscript. All proper subgroups have fixed points.

\begin{proposition}\label{q8}
For every $S_3$-Galois extension $L/K$ there are curves $C,D$ of
arbitrarily large genus, with geometric automorphism group $Q_8$,
whose isomorphism scheme is
\[
 \Spec L^{A_3}\ \amalg\ \Spec L^{\gs{(12)}}\
             \amalg\ \Spec L^{\gs{(12)}} .
\]
They are nonisomorphic over $K$, and they become isomorphic over
every nontrivial intermediate field in $L$. No realization of their
full isomorphism-field condition in genus at least two has abelian
geometric automorphism group.
\end{proposition}

\begin{proof}
Proposition~\ref{groupreduce} realizes the two cocycles with all
geometric maps defined over $L$. The orbit decomposition just
computed consists of one sign orbit and two natural three-letter
orbits, giving the scheme by the equivalence for finite \'etale
schemes. The Sylow subgroups are proper, so the relation fails
\eqref{syltest} at $J=\G$. The inflation observation rules out
abelian realizations also after enlarging the splitting field.
\end{proof}

For example, the splitting field of $X^3-2$ over $\Q$ has this
group by Eisenstein irreducibility and the nonsquare discriminant.
The minimal fields in Proposition~\ref{q8} are the quadratic field
$\Q(\sqrt{-3})$ and the cubic field $\Q(\sqrt[3]{2})$ up to
embedding. The two orbits of size three give two different points
on the isomorphism scheme with isomorphic residue fields.

\begin{remark}
Cohomology classes in the example agree on every cyclic subgroup.
They therefore satisfy the rational isogeny criterion of
Section~\ref{integral}. They will fail the modular test at $3$,
since $S_3$ has a normal subgroup of order three with cyclic
quotient. The criterion concerns units in a particular group algebra,
so such failure alone does not rule out a prime-to-three isogeny
by other means.
\end{remark}

\section{Finite fields and simultaneous degree conditions}\label{ff}
For a finite field $K=\F_q$ write $K_j=\F_{q^j}$ in a common
algebraic closure. Its absolute Galois group is procyclic, generated
topologically by $x\mapsto x^q$. We use the usual subfield and
cyclicity theorems for finite fields \cite{ln}. In particular
\[
 K_i\cap K_j=K_{\gcd(i,j)},\qquad
 K_iK_j=K_{\lcm(i,j)}.
\]

\subsection{All systems over a finite field}
Fix an integer $N\ge1$ and an equivalence relation $R(d)$ on the
label set for every $d\mid N$. Assume
\begin{equation}\label{degrees}
 R(N)=I\times I,\qquad R(d)\subseteq R(e)\quad(d\mid e\mid N).
\end{equation}
Extend the notation to all positive integers by
\[
 R[j]=R(\gcd(j,N)).
\]
The brackets distinguish the extension to arbitrary arguments from
the initial divisor data.

\begin{theorem}\label{finsys}
Over every $\F_q$ there are curves of arbitrarily large common genus
whose isomorphism relations over $K_j$ are simultaneously $R[j]$
for every $j\ge1$. All geometric maps are defined over $K_N$.
The three group choices of Theorem~\ref{main} are available.

Conversely every finite list of geometrically isomorphic curves of
genus at least two over $\F_q$ gives such a system for some $N$.
The following are equivalent for the data \eqref{degrees}.
\begin{enumerate}
\item They have a realization of genus at least two with abelian
geometric automorphisms.
\item They have one with nilpotent geometric automorphisms.
\item For every $a,b\mid N$ one has
\begin{equation}\label{gcdcond}
 R(\gcd(a,b))=R(a)\cap R(b).
\end{equation}
\item Each pair of labels has a positive integer $m$ for which
the degrees of isomorphism are exactly $m\Z_{>0}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The subgroup of index $d$ in $\Gal(K_N/K)$ has fixed field $K_d$.
Every subgroup is of this form. Conditions \eqref{degrees} amount
to admissibility, since conjugation is trivial. The intersection
formula and \eqref{inter} give the asserted relations for arbitrary
$j$. For the converse, choose a common finite splitting field of
all the isomorphism schemes using Lemma~\ref{etale}. Such a field is
some $K_N$.

The equivalence of the two group conditions with \eqref{syltest}
follows from Theorem~\ref{abel}, since the splitting group is cyclic.
If a different splitting field is initially used for a realization,
one may take a common multiple of the two splitting degrees and use
the inflation observation following Corollary~\ref{minimalfailure}.

For the translation of \eqref{syltest}, let $J$ have index $d$.
The index in the full cyclic group of its Sylow $p$-subgroup is
\[
 b_p(d)=N/p^{v_p(N/d)}.
\]
We may include all primes dividing $N$, taking $b_p(d)=N$ when
the subgroup is trivial. For $N>1$ these indices have gcd $d$.
Hence \eqref{gcdcond} gives
\begin{equation}\label{bp}
 R(d)=\bigcap_{p\mid N}R(b_p(d)).
\end{equation}
Conversely for each fixed $p$, the possible indices $b_p(d)$ form
a chain under divisibility. The index at $\gcd(a,b)$ is the smaller
of the indices at $a,b$. Intersecting \eqref{bp} thus gives
\eqref{gcdcond}. When $N=1$ both statements are automatic.

For a given pair the set of divisors at which it agrees is nonempty
and upward closed. Under \eqref{gcdcond} its gcd belongs to it, so
the set consists exactly of the divisors of $N$ divisible by that
gcd. The rule for $R[j]$ gives the asserted set of multiples. The
converse follows by applying the same divisibility statement to each
pair.
\end{proof}

\begin{corollary}\label{finitepairs}
Over each fixed finite field the possible nonempty sets of finite
isomorphism degrees of pairs of curves of genus at least two are
exactly the nonempty finite unions of sets of positive multiples.
The same prescribed union can be obtained for every distinct pair
of labels in a list of any given finite size.
\end{corollary}

\begin{proof}
For any list of divisors in \eqref{degrees}, the degrees of agreement
for a pair form the union of the sets of multiples of its successful
divisors. Conversely take $N$ equal to the lcm of the prescribed
integers. At a divisor of $N$ use the universal relation if any
prescribed integer divides it, and the diagonal relation otherwise.
Apply Theorem~\ref{finsys}.
\end{proof}

Goldstein, Guralnick, Howe and Zieve already give the answers to
their Questions 1.11 and 1.12 about arbitrarily large lists and
prescribed minimal degrees with a choice of finite field of given
characteristic \cite{gghz}. Here the field itself is fixed. Their
Question 1.13 on prescribing the Frobenius action on the full
geometric automorphism group follows from Bragg's
Theorem~\ref{bragg}, since any automorphism of a finite group has
finite order and hence defines a continuous procyclic action.

\subsection{When different pairs require different degrees}
Suppose a symmetric array $m_{ij}\mid N$ with $m_{ii}=1$ is given.
For the rule
\[
 i\,R(d)\,j\quad\Longleftrightarrow\quad m_{ij}\mid d
\]
to give the relations in Theorem~\ref{finsys}, the exact condition
is
\begin{equation}\label{ultra}
 m_{ik}\mid\lcm(m_{ij},m_{jk})\qquad(i,j,k\in I).
\end{equation}
Indeed transitivity at the lcm gives necessity, and divisibility
gives sufficiency. The gcd condition then holds automatically.
Thus \eqref{ultra} characterizes the least-degree arrays in the
abelian case. In terms of valuations the triangle condition is
\[
 v_p(m_{ik})\le\max\{v_p(m_{ij}),v_p(m_{jk})\}.
\]
One can prescribe the nested equivalence relations separately for
each prime and then intersect them.

For example let the three pairwise least degrees be
$m_{12}=6$, $m_{23}=10$, $m_{13}=15$. Each divides the lcm of
the other two. At degree six the first two labels merge, at degree
ten the last two merge, and at degree fifteen the first and last
merge. They all agree at degree thirty. Such a system admits
abelian geometric automorphisms even though none of the three
pairwise least degrees divides another.

In contrast, take two labels with minimal degrees $6$ and $10$
for the same pair and no others. Their degree set omits $2$.
No nilpotent geometric automorphism group realizes this pair
over a finite field, even after enlarging the field of definition
of the geometric automorphisms. The metabelian construction does
realize it.

\subsection{A bound in terms of minimal degrees}
When the prescribed family agrees on every pair or on none at
each degree, the size bound in Section~\ref{sizes} admits a direct
description. Let $\D$ be the antichain of minimal degrees, and
let $\mathcal B$ now denote the set of maximal divisors $b\mid N$
which are divisible by no member of $\D$. For each such $b$ the
subgroup $U_b$ of index $b$ is a minimal failure. Its order is
$N/b$. The mark idempotent at $U_b$ has orbit coefficients
\[
 e_{U_b}=\sum_{d\mid N/b}
       \frac{\mu_{\Z}(d)}{bd}\,[\G/U_{bd}].
\]
Here $U_{bd}$ means the subgroup of index $bd$. This is
\eqref{idempotent} with $N_\G(U_b)=\G$. Its least positive
denominator is $b\,\rad(N/b)$. Multiplication by that denominator
gives positive and negative parts of common size
\[
 m_b=b\,\rad(N/b)\,2^{\omega(N/b)-1}.
\]
In particular the system on $r$ labels admits a permutation
realization of common size at most
\[
 (r-1)\sum_{b\in\mathcal B} m_b .
\]
For each $b$ give the labels the mixtures of the two parts used
in Theorem~\ref{cost}. Differing marks at $U_b$ detect failure
at every subgroup containing it. At successful subgroups all
marks of the restrictions agree. If the sum is zero one may use
the trivial action on the empty set or add common fixed points.
This bound does not assert that there can be no further cancellation
between coordinates.

\section{Torsors and degree divisibility over finite fields}\label{torsor}
The least-degree property in Theorem~\ref{finsys} extends to a
setting in which the acting group can have positive dimension. It
is the geometric component group that matters.

\begin{theorem}\label{lang}
Let $G$ be a smooth algebraic group of finite type over $K=\F_q$
and let $T$ be a torsor under $G$. If the geometric component group
$H=\pi_0(G_{\barK})$ is nilpotent, there is a unique positive integer
$m$ with
\begin{equation}\label{langdegrees}
 T(K_j)\ne\varnothing\quad\Longleftrightarrow\quad m\mid j.
\end{equation}
In fact $m$ equals the gcd of the lengths of the Frobenius orbits on
the geometric components of $T$, and this gcd is attained as an orbit
length.
\end{theorem}

\begin{proof}
Use a right torsor convention. Choose a geometric component of
$T$ as origin. The components identify with $H$ since a geometric
point trivializes the torsor. Arithmetic Frobenius induces on them
a permutation
\[
 \sigma_T(x)=h\sigma(x)
\]
for some $h\in H$, with $\sigma$ the automorphism of $H$ induced
by Frobenius on $G$. This follows from compatibility of Frobenius
with right translations. A component is defined over $K_j$ exactly
when it is stable under $\sigma_T^j$. Such a component is a torsor
over $K_j$ under the connected identity component $G^0_{K_j}$.
Lang's theorem \cite{lang} gives a rational point on it. Conversely
a rational point lies on a stable component. Thus the splitting
test is exactly existence of an $x$ satisfying
\[
 h\sigma(h)\cdots\sigma^{j-1}(h)\sigma^j(x)=x.
\]

Let $A$ be the finite cyclic group generated by the permutation
$\sigma_T$. Right translations by $H$ act regularly on the
component set and are normalized by $A$. This gives an affine action
of $A$ on a torsor under $H$ with a genuine automorphism action
of $A$ on $H$. Indeed $\sigma_T^a=1$ implies $\sigma^a=1$ by
testing all right translations. One can use left translations instead
by replacing $x$ by $x^{-1}$.

Let $m$ be the gcd of the cycle lengths, and put $J=\gs{\sigma_T^m}$.
For each prime $p\mid |J|$ choose a cycle of length $l$ for which
$v_p(l)=v_p(m)$. The stabilizer of a point of this cycle inside
$J$ has index $l/m$ since $m\mid l$. It contains the Sylow
$p$-subgroup of $J$. The proof of Proposition~\ref{nil} applies
to this affine torsor action, so $J$ fixes a point. Its cycle length
divides $m$ and is a multiple of $m$, hence equals $m$. All other
cycle lengths are multiples of $m$, proving \eqref{langdegrees}.
\end{proof}

In particular, $m$ divides $|H|$, by summing the lengths of the
orbits. For a connected group the formula gives $m=1$. For an
arbitrary smooth group of finite type, the same argument up to
the cyclic fixed-point step shows that the splitting degrees are
a finite union of sets of multiples. Their reduction to a single
set of multiples can fail even for finite \'etale groups, by applying
Corollary~\ref{finitepairs} to $\D=\{2,3\}$ and taking the
isomorphism scheme as torsor.

\begin{corollary}
For any two geometrically isomorphic smooth projective curves over
$\F_q$ of genus zero, or of genus one in characteristic greater than three, the degrees of isomorphism fields form
a single set of multiples.
\end{corollary}

\begin{proof}
In genus zero the geometric automorphism group is the connected
smooth group $\operatorname{PGL}_2$. In genus one, after choosing
a geometric origin, it is the semidirect product of the elliptic
curve acting by translations with its pointed automorphism group.
The pointed group is finite \'etale by the tangent argument of
Proposition~\ref{insepar}. It need not be nilpotent in every
characteristic, so a component argument alone requires care.

Instead Lang's theorem supplies rational origins on both genus-one
curves, regarded as torsors under their Jacobians. After translating
the origins, isomorphism over any extension is equivalent to
pointed isomorphism. For characteristic greater than three the
pointed automorphism group is cyclic by the classification of
elliptic curve automorphisms \cite[Chapter III]{silverman}. This
gives the assertion in those characteristics by Theorem~\ref{lang}.
\end{proof}

\subsection{Fibres of monomial maps}
As an application to torsors that admit explicit equations, consider
an integral matrix $E=(e_{ij})$ with $r$ rows and $s$ columns and a
target $a\in(K^\times)^r$. The equations
\begin{equation}\label{mono}
 \prod_{j=1}^s X_j^{e_{ij}}=a_i,\qquad 1\le i\le r,
 \qquad X_j\ne0
\end{equation}
define a fibre of a homomorphism of split tori. Its kernel can be
nonsmooth when the characteristic divides an elementary divisor.
We give the degree test directly, so that this case is included.

Choose unimodular matrices $U,V$ putting $UEV$ in Smith normal
form with positive nonzero entries $d_1,\ldots,d_b$ and all
other entries zero. The row operations act by the corresponding
monomial transformations on the target. The column operations
give changes of source coordinates. Both are invertible over $K$,
since a negative exponent is permitted on a torus and the inverse
matrices are integral. Call the transformed target $w$.

\begin{proposition}\label{smith}
If any $w_i$ with $i>b$ differs from one, \eqref{mono} has no
solution over any extension. Otherwise let $m_i$ be the multiplicative
order of $w_i$ for $i\le b$. Put
\begin{equation}\label{B}
 B=\lcm_{i\le b}
 \left(m_i\prod_{\ell\mid m_i}\ell^{v_\ell(d_i)}\right).
\end{equation}
Then the least splitting degree is $\ord_B(q)$ and the splitting
degrees are all its multiples. An empty lcm and the order modulo
one are taken to be one.
\end{proposition}

\begin{proof}
The zero rows give exactly the stated consistency condition. The
remaining equations are independent equations $Y_i^{d_i}=w_i$,
with any remaining coordinates free. In the cyclic multiplicative
group of order $M=q^j-1$ the image of the power map is the subgroup
of order $M/\gcd(M,d_i)$. Thus we need
\[
 m_i\mid M/\gcd(M,d_i)\qquad(i\le b).
\]
For a prime $\ell\mid m_i$ the condition is equivalent to
\[
 v_\ell(M)\ge v_\ell(m_i)+v_\ell(d_i).
\]
For every other prime there is no requirement from this coordinate.
The combined condition is $B\mid q^j-1$. Every prime dividing $B$
divides some $m_i$ and hence divides $q-1$, so $q$ is invertible
modulo $B$. This proves the result.
\end{proof}

For example $Y^8=1$ over $\F_5$ is already soluble in degree one,
whereas $Y^8=-1$ requires $16\mid 5^j-1$, first true in degree
four. A power of the characteristic in $d_i$ never changes the
answer. This also follows from bijectivity of Frobenius on every
finite extension. The examples illustrate why the exponent
contribution in \eqref{B} involves precisely the primes of the
target order.

\section{From subgroup tests to units in a group algebra}\label{integral}
We return to arbitrary $K$ and a finite Galois extension $L/K$.
The finite group $H$ again has a given action of $\G=\Gal(L/K)$.
Let $z,w$ be cocycles with values in $H$. For a commutative ring $R$
write $R[H]$ for the group algebra, with the action of $\G$ extended
$R$-linearly. The main equation in this section is
\begin{equation}\label{unit}
 u w(g)= z(g)g(u)\quad(g\in\G),\qquad u\in R[H]^\times .
\end{equation}
Requiring $u$ to be a group element recovers the original isomorphism
test. Allowing units in the group algebra will instead give isogenies
of the Jacobians.

\subsection{Two actions at once}
Let $B=H\rtimes\G$ for the given action. To each cocycle $z$ attach
a $B$-set $X_z$ with underlying set $H$ and action
\begin{equation}\label{Bact}
 (a,g)\cdot x=a g(x) z(g)^{-1}.
\end{equation}
Indeed acting first by $(a',g')$ and then by $(a,g)$ gives
\[
 a g(a') (gg')(x)g(z(g'))^{-1} z(g)^{-1}
 =a g(a')(gg')(x)z(gg')^{-1},
\]
as needed. The group $H$ acts by its left regular action. The
stabilizer of the identity of $H$ in this set is the graph subgroup
\[
 \G_z=\{(z(g),g):g\in\G\}.
\]
In particular $X_z$ is transitive, and $X_z\simeq B/\G_z$.

\begin{lemma}\label{unitmod}
Isomorphisms of left $R[B]$-modules from $R[X_z]$ to $R[X_w]$
correspond bijectively to the solutions of \eqref{unit}. The map
associated to $u$ is right multiplication by $u$ after identifying
both underlying $R$-modules with $R[H]$.
\end{lemma}

\begin{proof}
Any map commuting with left multiplication by $H$ is right
multiplication by the image $u$ of $1$. It is invertible precisely
when $u$ is a unit, as follows by applying the same description to
its inverse. Commutation with $(1,g)$ requires
\[
 g(x)z(g)^{-1}u=g(x)g(u)w(g)^{-1}.
\]
At $x=1$ this is equivalent to \eqref{unit}, and conversely the
equation implies it for every $x$. The two subgroups used generate
$B$.
\end{proof}

For $J\le\G$ write
\[
 J_z=\{(z(g),g):g\in J\}.
\]
Then $1\in X_z$ is fixed by $J_z$. The set $X_w$ has a $J_z$-fixed
point if and only if the original two cocycles agree over $J$. This
last observation will recover the original tests from the modules.

\subsection{Rational coefficients}
\begin{theorem}\label{rationalcrit}
Equation \eqref{unit} has a solution over $\Q$ if and only if the
two cocycles agree over every cyclic subgroup of $\G$.
\end{theorem}

\begin{proof}
Suppose they agree over all cyclic subgroups. For $(a,g)\in B$
choose $t\in H$ such that $tw(\gamma)=z(\gamma)\gamma(t)$ for
$\gamma\in\gs g$. Right multiplication by $t$ then intertwines
the two actions of $H\rtimes\gs g$, by the calculation in
Lemma~\ref{unitmod}. In particular the numbers of fixed points of
$(a,g)$ agree in $X_z$ and $X_w$. Their permutation characters
are equal, so their complex permutation modules are isomorphic by
ordinary character theory \cite{serrerep}.

The vector space of matrices commuting with the two actions in the
intertwining sense is defined by homogeneous rational linear equations.
A rational basis of this space remains a basis over $\C$. The
determinant on the space is a rational polynomial nonzero at some
complex point. As $\Q$ is infinite, it is nonzero somewhere on the
rational space. This proves rational equivalence, and
Lemma~\ref{unitmod} gives the desired unit.

Conversely a rational unit gives equality of characters on $B$.
For $J=\gs g$ the subgroup $J_z$ is cyclic with generator $(z(g),g)$.
That element fixes a point on $X_z$ and hence a point on $X_w$.
This gives agreement on $J$.
\end{proof}

It is important here that the permutation characters are computed
on $B$, not merely on $\G$. The left regular action ensures that an
intertwiner can be applied as a linear combination of actual
automorphisms to any object on which $H$ acts. Testing a single
representation of $H$ would in general lose this property.

\subsection{Modular coefficients}
For a prime $\ell$ let $\mathcal C_\ell$ be the class of finite
groups with a normal $\ell$-subgroup and cyclic quotient. Equivalently
a group in the class has a normal Sylow $\ell$-subgroup with cyclic
quotient of order prime to $\ell$. Indeed the preimage of the
$\ell$-part of the original cyclic quotient is a normal Sylow
subgroup. The class is closed under subgroups, quotients and
isomorphisms. In particular it contains cyclic groups and
$\ell$-groups.

We use the fixed-point criterion for permutation modules in positive
characteristic, also referred to as Conlon's criterion. See \cite{conlonref}, \cite[Lemma 2.1]{webster}
and the linearization formula in \cite[Lemma 3.5]{hy}.

\begin{theorem}[Permutation module criterion]\label{conlon}
Let $X,Y$ be finite sets with an action of a finite group $B$ and
let $k$ be a field of characteristic $\ell>0$. Then
$k[X]\simeq k[Y]$ as $k[B]$-modules if and only if
\[
 \abs{X^D}=\abs{Y^D}\qquad(D\le B,\ D\in\mathcal C_\ell).
\]
The equality is an equality of integers.
\end{theorem}

This criterion concerns isomorphisms of modules prior to
semisimplification. Ordinary traces in the field would only record
fixed-point numbers modulo $\ell$. The additional subgroups in
$\mathcal C_\ell$ also play a role even if $\G$ has no noncyclic
Sylow subgroups.

\begin{theorem}\label{modcrit}
For every prime $\ell$, the following conditions are equivalent.
\begin{enumerate}
\item The cocycles agree over every $J\le\G$ with $J\in\mathcal C_\ell$.
\item Equation \eqref{unit} has a solution over $\F_\ell$.
\item Equation \eqref{unit} has a solution over the local ring
$\Z_{(\ell)}=\{a/b\in\Q:\ell\nmid b\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose the first condition holds, and take $D\le B$ in
$\mathcal C_\ell$. Its image $J$ under projection to $\G$ lies
in $\mathcal C_\ell$. An intertwining element for $J$ gives a
bijection of the two sets as $H\rtimes J$-sets by right
multiplication. Restricting to $D$ proves the fixed-point condition
of Theorem~\ref{conlon}. Apply that theorem and
Lemma~\ref{unitmod}.

Conversely, a solution over $\F_\ell$ implies equality of the
fixed-point counts in Theorem~\ref{conlon}. If $J\le\G$ lies in
the class, so does $J_z$. Its fixed point $1$ on $X_z$ implies
a fixed point on $X_w$. That is the desired agreement over $J$.

Reduction modulo $\ell$ takes a local-ring solution to a field
solution. For the converse, observe that \eqref{unit} without
invertibility asks for a fixed vector of the linear extension of
the action \eqref{star} on the basis $H$. Over \emph{any}
coefficient ring such vectors are the sums
\begin{equation}\label{orb}
 u=\sum_{O\in\mathcal O} b_O\sum_{t\in O}t
\end{equation}
over the orbits $\mathcal O$ of \eqref{star}. This follows from
constancy of the coefficients on each orbit. Given a solution over
the residue field, lift the coefficients in \eqref{orb} to integers.
The determinant of right multiplication by the lift is nonzero
modulo $\ell$. The multiplication matrix is therefore invertible
over $\Z_{(\ell)}$. Its inverse commutes with left multiplication
by $H$, so the lift is a unit as required.
\end{proof}

The orbit sum in \eqref{orb} is a way of lifting an intertwining
equation even when $\ell$ divides $|\G|$. An averaging map with
denominator $|\G|$ would not justify this step.

\begin{corollary}[Simultaneous prime avoidance]\label{avoid}
Let $\Sigma$ be a finite set of primes. Suppose the cocycles agree
over all cyclic subgroups and over every subgroup belonging to
$\mathcal C_\ell$ for at least one $\ell\in\Sigma$. Then there are
$u,v\in\Z[H]$ and a positive integer $a$ divisible by no prime
of $\Sigma$ such that
\begin{align}
 u w(g)&=z(g)g(u),&
 v z(g)&=w(g)g(v)\quad(g\in\G),\label{ints}\\
 uv&=vu=a\cdot 1.\label{aa}
\end{align}
Conversely, existence of such $u,v,a$ implies the stated agreements.
\end{corollary}

\begin{proof}
For each prime in the set choose a solution over the residue field.
Use the Chinese remainder theorem independently for each coefficient
in \eqref{orb} to find one integral solution of the linear equation
with these reductions. If $\Sigma$ is nonempty, the determinant
$\Delta$ of right multiplication is nonzero and avoids all primes
of $\Sigma$. If $\Sigma$ is empty use Theorem~\ref{rationalcrit}
and clear denominators to obtain a nonzero determinant.

Take $a=|\Delta|$. The adjugate matrix up to sign is $a$ times
the inverse, so $v=a u^{-1}$ lies in $\Z[H]$. Inverting the
intertwining relation over $\Q$ gives the other equation in
\eqref{ints}. Conversely \eqref{ints}--\eqref{aa} give units over
$\Q$ and over each $\F_\ell$ in the set. Apply
Theorems~\ref{rationalcrit} and~\ref{modcrit}.
\end{proof}

For primes $\ell\nmid|\G|$ the extra condition is automatic from
cyclic agreement, because an $\ell$-subgroup of $\G$ is trivial.
There is no restriction on whether $\ell$ divides $|H|$.

\section{Isogenies of the Jacobians}\label{jacobians}

Let $C/K$ be a reference curve as in Section~\ref{descent} with
$\Aut(C_L)=H$ containing all the geometric automorphisms. Write
$A=\Jac C$. We use the covariant action on the Jacobian. For
$h\in H$ it is the map $h_*$, or equivalently $(h^{-1})^*$,
on divisor classes of degree zero. In particular we obtain a ring
homomorphism
\begin{equation}\label{push}
 \Z[H]\longrightarrow \End_L(A_L),\qquad h\longmapsto h_*.
\end{equation}
It is equivariant for the descent actions. These facts also follow
from the degree-zero Picard functor and hold without a rational
base point \cite{milne,blr}. In particular the chosen identification
$(C_z)_L\simeq C_L$ identifies $(\Jac C_z)_L$ with $A_L$ and
gives descent action $z(g)_*\sigma_g$ on the latter, with $\sigma_g$
now denoting the natural semilinear action on $A_L$.

\begin{theorem}\label{jac}
Let $C_z,C_w$ be two of the twists, and $\Sigma$ a finite set of
primes. Suppose that
\begin{equation}\label{jaccond}
 (C_z)_{L^J}\simeq(C_w)_{L^J}
\end{equation}
for all cyclic subgroups $J\le\G$ and for all $J\le\G$ in
$\mathcal C_\ell$ with $\ell\in\Sigma$. Then there exist
$K$-isogenies
\[
 U:\Jac C_w\longrightarrow\Jac C_z,\qquad
 V:\Jac C_z\longrightarrow\Jac C_w
\]
whose two composites are multiplication by an integer $a>0$
prime to every member of $\Sigma$. In particular both degrees avoid
$\Sigma$. One may include the characteristic in $\Sigma$ if it is
positive and the hypotheses hold.
\end{theorem}

\begin{proof}
Lemma~\ref{fixed} and Corollary~\ref{avoid} supply $u,v$ satisfying
\eqref{ints}--\eqref{aa}. Apply the ring map \eqref{push}. The
image $u_*$ is an endomorphism of $A_L$ with
\[
 u_* w(g)_* \sigma_g=z(g)_* \sigma_g u_* .
\]
Thus it intertwines the descent data from $C_w$ to $C_z$ on
Jacobians and descends to $U$. The image of $v$ descends to $V$
with the opposite direction. Equation \eqref{aa} gives the two
composites after extension to $L$, hence over $K$.

Multiplication by $a$ on a $g$-dimensional abelian variety is finite
surjective of degree $a^{2g}$ \cite{mumford}. Both maps are therefore
surjective and have finite kernels as group schemes. Their degrees
multiply to $a^{2g}$ by multiplicativity of total field degree. This
uses the full degree, so no separability assumption is needed.
\end{proof}

\subsection{What is detected by the subgroup condition}
For one pair write $\mathcal U$ for the successful subgroups, as
above. Suppose every cyclic subgroup is in $\mathcal U$. Define
\begin{equation}\label{bad}
 \mathcal E=\{\ell:\text{some }J\le\G,\ J\in\mathcal C_\ell,
                                    \ J\notin\mathcal U\}.
\end{equation}
This is a finite set of primes dividing $|\G|$. By
Corollary~\ref{avoid}, $\mathcal E$ is exactly the set of prime
divisors common to all the positive integers $a$ in
\eqref{ints}--\eqref{aa}. In particular every finite set of primes
outside $\mathcal E$ can be avoided simultaneously. The integer
$a$ and the elements $u,v$ can depend on that finite set.

The group algebra may have a kernel in \eqref{push}, and there may
also be homomorphisms of Jacobians that do not come from
\eqref{push}. Thus the criterion does not assert that each prime
in $\mathcal E$ must divide every isogeny degree. Neither does it
give an isomorphism of the Jacobians when $\mathcal E$ is empty.
For a single unit over $\Z$ one would have to solve all the local
conditions simultaneously with determinant $1$ or $-1$. The gap
between integral and rational similarity for permutation modules
is familiar in Gassmann equivalence and in constructions of isomorphic
Jacobians \cite{scott,prasad}. In our setting the principal
polarizations need not be preserved. For the Torelli theorem the extra structure of a principal
polarization is essential \cite{milne}.

\begin{corollary}\label{torsion}
Under the assumptions of Theorem~\ref{jac}, for every positive
integer $n$ supported on $\Sigma$ the map $U$ gives a $K$-isomorphism
\[
 (\Jac C_w)[n]\simeq(\Jac C_z)[n]
\]
of finite commutative group schemes. The same $U$ works for every
such $n$. In particular, for $\ell\in\Sigma$ different from the
characteristic the integral $\ell$-adic Tate modules are isomorphic
as Galois modules.
\end{corollary}

\begin{proof}
Since $a$ is invertible modulo $n$, choose $b$ with $ab\equiv1\bmod n$.
Then $[b]V$ restricts to an inverse on $n$-torsion by the two
composition laws. The maps induced by $U$ are compatible with
multiplication between successive powers of each prime, giving the
asserted inverse limit.
\end{proof}

The hypotheses are unchanged in form after extension of the ground
field. If $F/K$ has image $J_F$, apply the same theorem to the
subgroups of $J_F$ and the extension $LF/F$. In fact the group
algebra criterion provides an admissible system of relations on
each of the original labels.

\begin{proposition}\label{envelope}
Fix $\Sigma$. For $J\le\G$ put
\[
 B^\Sigma_J=
 \bigcap_{\substack{D\le J\\
  D\text{ cyclic or }D\in\mathcal C_\ell\text{ for some }\ell\in\Sigma}}
 R_D.
\]
Then $B^\Sigma$ is an admissible system and $R_J\subseteq B^\Sigma_J$.
For each pair in $B^\Sigma_{J_F}$ there is an isogeny over $F$
of degree avoiding $\Sigma$. The system $B^\Sigma$ is the largest
admissible system agreeing with $R$ on the tested subgroups.
\end{proposition}

\begin{proof}
An intersection of equivalence relations is an equivalence relation.
Conjugation permutes the subgroups of the indicated types, and
restriction to a smaller $J$ removes conditions. The trivial
subgroup has universal relation. The inclusion follows from
\eqref{R2}, and equality holds if $J$ itself is tested.
Any other admissible system agreeing on the tested subgroups must
at $J$ be contained in each of the relations in the intersection.
The isogeny assertion follows from Theorem~\ref{jac}, since the
restricted cocycles agree on precisely the prescribed subgroups
of $J_F$.
\end{proof}

For $\Sigma=\varnothing$ the construction simply keeps all cyclic
tests. It follows that disagreement at a noncyclic group can be
invisible to the rational isogeny criterion. For $\G=S_3$ in
Proposition~\ref{q8}, the set \eqref{bad} is exactly $\{3\}$.
Indeed $S_3$ is the only failure subgroup and it has a normal Sylow
$3$-subgroup and no normal Sylow $2$-subgroup. Thus the two
Jacobians admit isogenies avoiding any prescribed finite list of
primes omitting $3$.

\subsection{A specialization using only ordinary characters}
When the reference group has trivial Galois action, $z,w$ are
homomorphisms. Cyclic agreement then says that $z(g)$ and $w(g)$
are conjugate in $H$ for each $g$. One can obtain rational
intertwiners without adjoining $\G$ to $H$. For each irreducible
complex representation $\rho$ of $H$, the representations
$\rho\circ z$ and $\rho\circ w$ have identical characters, hence
an invertible intertwiner. Under
\[
 \C[H]\simeq\prod_{\rho}\End_{\C}(V_\rho)
\]
these intertwiners give a unit. In the rational space of solutions
to the linear equations $u w(g)=z(g)u$, the determinant of right
multiplication is a nonzero polynomial by the complex solution.
It follows that a rational solution with nonzero determinant exists.
This gives a second proof of the rational isogeny assertion for
the symmetric and alternating constructions. The semidirect product
proof additionally covers the nonconstant automorphism schemes in
Section~\ref{meta} and does not use semisimplicity for modular
coefficients.

\section{Everywhere local isomorphism over number fields}\label{arithmetic}

We prove a version of Theorem~\ref{localintro} allowing a different
degree prescription for every pair of labels. We also keep track of
whether one field of a given degree can witness all the agreements
at that degree.

\subsection{A choice of splitting extension}
Let $K$ be a number field. For integers $n_p\ge1$ at finitely many
primes $p$, consider the abelian group
\[
 \G=\prod_p (\Z/p\Z)^{n_p}.
\]
All projections below refer to this product decomposition.

\begin{lemma}\label{smallD}
There exists a finite Galois extension $L/K$ with group $\G$ in
which every decomposition group can be generated by at most two
elements. The extension can be taken unramified at any specified
finite set of finite places.
\end{lemma}

\begin{proof}
For each cyclic factor of order $p$ choose a different rational
prime $l\equiv1\bmod p$, unramified in $K$ and away from the
specified places. These choices are possible by Dirichlet's theorem
on primes in progressions \cite{davenport}. Take the unique degree
$p$ subfield of $\Q(\zeta_l)$. Existence and uniqueness follow from
cyclicity of $(\Z/l\Z)^\times$.

The compositum $L_0$ over $\Q$ of these subfields has the direct
product group by the Chinese remainder description of the Galois
group of the cyclotomic field with conductor the product of the $l$.
Only the prime $l$ ramifies in the corresponding factor at finite
places, and it is totally ramified there. These are the usual prime
conductor ramification facts \cite{washington,neukirch}. In
particular inertia at that prime in $L_0/\Q$ is precisely the
indicated cyclic factor, since it projects trivially to every other
factor and surjectively to this one.

The intersection $L_0\cap K$ is Galois over $\Q$ since $L_0/\Q$
is abelian. It is unramified at all the selected primes. Every one
of the inertia factors therefore acts trivially on it. They generate
the full group, so $L_0\cap K=\Q$. Since $L_0/\Q$ is Galois,
$L=L_0K$ has group $\G$ over $K$.

At a finite place of $L$ inertia in $L/K$ maps into inertia in
$L_0/\Q$ by restriction, which is injective on $\Gal(L/K)$.
The image is cyclic or trivial, and trivial at the specified places.
The quotient of the decomposition group by inertia is cyclic since
it acts faithfully on a finite residue field. A generator of inertia
and a lift of a generator of that quotient suffice. At archimedean
places the decomposition group has order at most two.
\end{proof}

In particular, each decomposition group $D$ has image in the
$p$-factor of dimension at most two. Its index in $\G$ is divisible
by $p^{n_p-2}$ if $n_p\ge2$. This estimate allows us to impose
local isomorphism without classifying the actual decomposition groups.

\subsection{Exact relations in each degree}
Take a positive integer $N$ and any divisor data $R(d)$ as in
\eqref{degrees}. Keep the notation $R[j]=R(\gcd(j,N))$. For two
labels set
\begin{equation}\label{gij}
 D_{ij}=\{d\mid N:i\,R(d)\,j\},\qquad g_{ij}=\gcd D_{ij}.
\end{equation}
This gcd exists since $N\in D_{ij}$. It need not belong to
$D_{ij}$.

\begin{theorem}\label{numberfield}
For any such data over a given number field $K$ there are curves
$C_i/K$ of arbitrarily large common genus with the following
properties.
\begin{enumerate}
\item The curves are pairwise isomorphic over each completion of $K$.
\item For every $j\ge1$ the relation of isomorphism over any extension
of degree $j$ is contained in $R[j]$. There exists an extension
$F_j/K$ of degree $j$ over which the relation is exactly $R[j]$.
\item The Jacobians of $C_i$ and $C_j$ are $K$-isogenous.
For any finite set $\Sigma$ of primes not dividing $g_{ij}$,
one may choose opposite isogenies of degrees prime to every
member of $\Sigma$, as in Theorem~\ref{jac}.
\end{enumerate}
The three group choices in Theorem~\ref{main} are available.
\end{theorem}

\begin{proof}
For $N=1$ use identical curves and any extensions of the required
degrees, which exist by Eisenstein's criterion. Assume $N>1$ and
put $a_p=v_p(N)$ for $p\mid N$. Use Lemma~\ref{smallD} with
$n_p=a_p+2$ at precisely those primes. In the notation of that
lemma set
\begin{equation}\label{fromindex}
 R_J=R\bigl(\gcd([\G:J],N)\bigr)\qquad(J\le\G).
\end{equation}
Conjugation preserves the index, passage to a smaller subgroup
multiplies the index, and the index of $1$ is divisible by $N$.
Thus \eqref{fromindex} gives admissible relations. Apply
Theorem~\ref{main}.

For a completion $K_v$ the subgroup $J_{K_v}$ is a decomposition
group, by identifying $LK_v$ with a completion of $L$ at a place
above $v$ \cite{neukirch}. The index is divisible by $N$ by the
choice of $n_p$. Therefore all labels are equivalent there.

If $[F:K]=j$, then $[\G:J_F]=[L\cap F:K]$ divides $j$. By
\eqref{degrees} the relation over $F$ is contained in $R[j]$.
For existence put $e=\gcd(j,N)$. The group $\G$ has a subgroup
$J$ of index $e$, obtained by taking a subspace of codimension
$v_p(e)$ in each $p$-factor. The field $L^J$ has degree $e$
and realizes the relation $R(e)=R[j]$. Choose an extension of
$L^J$ of degree $j/e$, using the polynomial $X^{j/e}-\pi$ at
a finite place where $\pi$ has valuation one if $j/e>1$.
The resulting $F_j$ preserves every agreement over $L^J$, and
the upper inclusion just proved prevents any extra agreement.

For the last assertion every cyclic subgroup projects to dimension
at most one in each $p$-factor. Hence the relation at such a subgroup
is universal. Suppose $\ell\nmid g_{ij}$. Some $d\in D_{ij}$ is
prime to $\ell$. If $J\in\mathcal C_\ell$, its projection to each
$p$-factor for $p\ne\ell$ is cyclic, since the normal
$\ell$-subgroup has trivial image there. Thus
\[
 \prod_{\substack{p\mid N\\p\ne\ell}}p^{a_p}
 \ \mid\ [\G:J].
\]
In particular $d$ divides this index. The pair agrees over $J$
by \eqref{fromindex}. Theorem~\ref{jac} now applies to any finite
set of such primes at once.
\end{proof}

\begin{corollary}\label{badexact}
For the construction of Theorem~\ref{numberfield}, the exceptional
prime set \eqref{bad} for a pair $i,j$ consists precisely of the
prime divisors of $g_{ij}$.
\end{corollary}

\begin{proof}
Only the reverse inclusion remains. If $\ell\mid g_{ij}$, the
Sylow $\ell$-subgroup of $\G$ has index prime to $\ell$ and
belongs to $\mathcal C_\ell$. Its index cannot be divisible by
any element of $D_{ij}$. Consequently \eqref{fromindex} fails
to identify the pair at that subgroup.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{localintro}]
Take $N=\lcm(\D)$ and set $R(d)$ equal to the universal relation
when some member of $\D$ divides $d$, and to the diagonal relation
otherwise. For distinct $i,j$ the set $D_{ij}$ contains $\D$ and
each member of $D_{ij}$ is divisible by some member of $\D$.
Hence $g_{ij}=\gcd(\D)$. Theorem~\ref{numberfield} gives all the
assertions.
\end{proof}

The simultaneous realization theorem also lets one choose different
isomorphism-degree sets for different pairs when the relations
satisfy transitivity at every degree. The transitivity requirement
belongs to this form with a common witness $F_j$. It cannot be
assumed in a classification that merely asks whether, for each
separate pair, some extension of that degree exists.

\begin{example}\label{separate}
Take a biquadratic extension $L/K$ of a number field and the
three-curve system from Section~\ref{marks} with two distinct
quadratic subfields. The pairs $(0,1)$ and $(0,2)$ each agree
over some quadratic extension, but $(1,2)$ needs a field containing
a copy of $L$. No quadratic field can serve both pairs. Thus the
relation defined by existential quantification over degree-two
extensions need not itself be an equivalence relation.
\end{example}

\subsection{Exact closed-point degrees at the lower end}
For any finite \'etale scheme $X/K$ let $\ind(X)$ be the gcd of
the degrees of its closed points. If $X$ is nonempty, this equals
the positive generator of the degrees of integral zero-cycles
on $X$. A zero-cycle may have negative coefficients.

\begin{proposition}\label{closed}
For the pair $i,j$ in Theorem~\ref{numberfield}, let
$X=\Isom(C_i,C_j)$. Then
\[
 \ind(X)=g_{ij},\qquad
 \min_{x\in X}[\kappa(x):K]=\min D_{ij}.
\]
Every minimal element of $D_{ij}$ under divisibility is the
degree of a closed point. If $g_{ij}=1$, the degrees of
$K$-isogenies from $\Jac C_i$ to $\Jac C_j$ have gcd one as well.
\end{proposition}

\begin{proof}
A point over a finite extension has image a closed point whose
degree divides the degree of the extension. Conversely every closed
point is rational over its residue field. By
Theorem~\ref{numberfield} every isomorphism degree is divisible by
some member of $D_{ij}$, and every member occurs as an isomorphism
degree. Thus every closed-point degree is divisible by some member
of $D_{ij}$. Taking an extension of degree equal to a minimal member
forces the resulting closed-point degree to be exactly that member.
This proves the first three assertions. For the last, apply
Theorem~\ref{numberfield} with one prime at a time.
\end{proof}

In particular for $\D=\{m,m+1\}$, $m\ge2$, one can subtract a
point of degree $m$ from one of degree $m+1$ to get a zero-cycle
of degree one. There is no effective zero-cycle of positive degree
below $m$. Both assertions hold in each pair of a list of any
finite size. When using the supersolvable metabelian realization,
each isomorphism scheme is a torsor under a finite \'etale group
with that geometric group. An abelian geometric group would
contradict Lemma~\ref{orbitavg}. A nilpotent geometric group with
all maps defined over the particular abelian extension used in
Theorem~\ref{numberfield} would contradict Proposition~\ref{nil}.

The last qualification about the splitting field is necessary.
The pair in Proposition~\ref{q8} already shows that geometric
nilpotence alone does not make the index decisive over number
fields. The phenomenon occurs for a finite disconnected torsor.
It gives no counterexample to a zero-cycle statement restricted to
torsors under connected linear algebraic groups \cite{totaro}.

\end{document}